\documentclass[10pt,a4paper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\allowdisplaybreaks[2]
\newcommand{\proofloc}[2]{\hyperref[#1]{#2, p.~\pageref*{#1}}}
\newcommand{\place}[1]{\phantomsection\label{#1}}
\newcommand{\currentheading}{}
\newtheorem*{statement}{\currentheading}
\newcommand{\startresult}[1]{\renewcommand{\currentheading}{#1}\begin{statement}}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcommand{\smallheading}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\newcommand{\itemline}[1]{\par\smallskip\noindent\hangindent=1.7em\hangafter=1\makebox[1.7em][l]{#1}\ignorespaces}
\newcommand{\entry}[3]{\noindent\hangindent=3em\hangafter=1\makebox[3em][l]{\if\relax\detokenize{#2}\relax\else\hyperref[#1]{#2}\fi}\hyperref[#1]{#3}\nobreak\leaders\hbox to .65em{\hss.\hss}\hfill\nobreak\hspace{.4em}\pageref{#1}\par}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Sharp collision bounds, fractional moments and limiting laws for fermionic measurement probabilities},pdfsubject={fermionic linear optics, Haar projection, fractional moments, determinantal sampling, random circuits}}
\title[The law of fermionic randomness]{Sharp collision bounds, fractional moments and limiting laws for fermionic measurement probabilities}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{27 December 2026}
\begin{document}
\begin{abstract}
Let $X$ be a Haar occupation probability for $k$ fermions in $n$ modes divided by its mean. Write $\Gamma$ for the one-body density, $\nu=\operatorname{Tr}\Gamma(I-\Gamma)$ and $\gamma=\nu n/[k(n-k)]$. As $\nu\to\infty$, every pure input satisfies $\liminf\gamma\mathbb E X^2\ge2$. Attainment of this bound forces
\[
 \mathbb E X^r\sim\Gamma(1+r)\gamma^{r(1-r)/2}
 \qquad(0<r\le2).
\]
No higher order follows from the second moment alone. For bounded blocks and for number-preserving preparations of bounded depth the formula holds for every fixed $r>0$. This proves Conjecture S7 of Cao, Tang and Eisert.

At positive limiting density the law converges in total variation to a product of independent exponential and lognormal variables. At vanishing density we obtain two Gaussian limits for the log probability in the preparation classes above. For these preparations a determinantal distribution computed from $\Gamma$ captures the random scale on a single circuit. Its total variation distance to the occupation law tends in probability to $1/e$.
\end{abstract}
\maketitle
\advance\abovedisplayskip by -1pt
\advance\belowdisplayskip by -1pt
\section*{Introduction}\label{opening}
Let a passive mode rotation act on \(k\) fermions in \(n\) orbitals, and measure the occupied set. Every specified output has mean probability \(1/\binom nk\) under the rotation. Dividing by that mean still leaves two sources of randomness. One can be recovered from the one-particle matrix. The other survives even when that matrix is known.

The predicted product law is moment indeterminate when the lognormal factor is nonconstant. Matching all positive integer moments cannot by itself identify it. We first realize the Gaussian component by traces on the measured plane. A second argument removes a rectangular Gaussian volume factor and identifies the fractional moments even when the scale diverges. The individual output probabilities lead to a determinantal comparison. For an arbitrary pure state the second moment is bounded below by testing the conditional mean against this comparison after leaving one Gaussian column unobserved. To transfer near equality to fractional powers we vary a determinant weight on the other columns.
\clearpage\section*{Contents}
{\small\setlength{\parindent}{0pt}
\entry{b1}{1}{The product law and its Gaussian factor}
\entry{b2}{2}{An integration identity in the presence of the state}
\entry{b3}{3}{The trace expansion at fixed degree}
\entry{b4}{4}{Why the color matrices become scalars}
\entry{b5}{5}{Recovering a law that the moments alone do not determine}
\entry{b6}{6}{The full Mellin law, including arbitrarily dilute profiles}
\entry{b9}{7}{Dividing out one rectangular determinant}
\entry{b10}{8}{The state on the remaining Gaussian columns}
\entry{b11}{9}{Wick traces see almost all the remaining fluctuation}
\entry{b12}{10}{Relative error and the limiting law}
\entry{b13}{11}{The two logarithmic laws at small defect density}
\entry{b14}{12}{A typical individual circuit}
\entry{b15}{13}{Entangled inputs and the replica-sector question}
\entry{b20}{14}{Increasing preparation depth at extensive defect}
\entry{b21}{15}{The determinantal comparison at each outcome}
\entry{collision}{16}{What the second moment determines}
\entry{question}{}{Open question}
\entry{references}{}{References}}
\Needspace{12\baselineskip}
\section*{Table of results}
\begingroup\small
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.17}
\noindent\begin{tabularx}{\linewidth}{@{}L{.238\linewidth}>{\raggedright\arraybackslash}X L{.216\linewidth}@{}}
\toprule
Hypotheses & Conclusion & Statement and proof\\ \midrule
Arbitrary pure inputs, $\nu\to\infty$ & $\liminf\gamma\mathbb E X^2\ge2$. If the limit is two the formula holds through order two and this endpoint is sharp. & \hyperref[theoremG]{Theorem G}\newline\proofloc{proofG}{Proof}\\
Bounded blocks, diverging defect & The moment formula holds for every fixed real \(r>0\), at arbitrary filling. & \hyperref[The-law190]{Theorem B}\newline\proofloc{The-law214}{Proof}\\
Four-mode products & A sequence of traces on the observed plane determines the Gaussian factor. & \hyperref[The-law31]{Theorem A}\newline\proofloc{The-law165}{Proof}\\
A single Haar circuit & Empirical laws converge with uniform or probability weights. & \hyperref[The-law461]{Theorem C}\newline\proofloc{The-law488}{Proof}\\
Bounded-depth circuits & The limit laws persist for entangled preparations. & \hyperref[The-law506]{Theorem D}\newline\proofloc{The-law514}{Proof}\\
\(\nu\ge cn\), \(D_0^7\log n=o(n)\) & The circuit depth may grow under an intersection bound. & \hyperref[The-law604]{Theorem E}\newline\proofloc{The-law610}{Proof}\\
One-particle density given & The likelihood ratio has an exponential limit under the determinant law. & \hyperref[The-law642]{Theorem F}\newline\proofloc{The-law697}{Proof}\\
\bottomrule
\end{tabularx}\par\endgroup
\Needspace{6\baselineskip}
\section*{\texorpdfstring{1.\enspace The product law and its Gaussian factor}{1. The product law and its Gaussian factor}}\label{b1}

Let \(n=4N,\ k=n/2,\ D=\binom nk\). Let \(P=UU^*\) be the Haar projection of rank \(k\), with \(v(P)\) the unit exterior product of the columns of the isometry \(U\), defined up to phase. For a unit \(k\)-fermion input \(\psi\) write
\[
X=D|\langle v(P),\psi\rangle|^2,\qquad
A=2\Gamma-I,\qquad S=2P-I,\qquad
T_j=\operatorname{Tr}((AS)^j),
\qquad b_n=\frac1n\operatorname{Tr}A^2 .
\]
Here \(\Gamma\) is the one-body density matrix of trace \(k\). Thus \(A\) is a traceless Hermitian contraction, \(T_j\) is real by cyclicity, and \(\mathbb E X=1\). The trace is \emph{unnormalized} in \(T_j\).

Start with the four-mode block family
\[
\psi=\bigwedge_{i=1}^{N}
\left(\sqrt{1-\lambda_i}\ e_{4i-3}\wedge e_{4i-2}
+\sqrt{\lambda_i}\ e_{4i-1}\wedge e_{4i}\right),
\quad 0\le\lambda_i\le1/2.
\]
Put \(\nu=\operatorname{Tr}\Gamma(1-\Gamma)=4\sum_i\lambda_i(1-\lambda_i)\) and \(\gamma_n=\nu/N=1-b_n\). No identical-distribution hypothesis is imposed on these parameters. Local orbital rotations are immaterial.

\par\Needspace{6\baselineskip}\place{The-law31}
\par\Needspace{5\baselineskip}\startresult{Theorem A}
Suppose \(\gamma_n\to\gamma\in(0,1]\). Then jointly, with convergence in the countable product topology,
\[
(X,T_1,T_2,\ldots)\ \Longrightarrow\
\left(E\exp(G-\tfrac12 v), Z_1,Z_2,\ldots\right),                 \tag{1}
\]
where the \(Z_j\) are independent real centered normals of variances \(j(1-\gamma)^j\),
\[
G=\sum_{j\ge1}(-1)^{j-1}Z_j/j,\qquad v=-\log\gamma ,
\]
and \(E\) is a mean-one exponential independent of the entire Gaussian sequence. In particular for \emph{every fixed real \(r>0\)}
\[
\mathbb E X^r=(1+o(1))\Gamma(1+r)
\gamma_n^{r(1-r)/2}.                 \tag{2}
\]
The same asymptotic holds without a limiting density if \(\liminf\gamma_n>0\), by subsequences. The corresponding entropy deficit \(\mathbb E X\log X\) tends to \(1-\gamma_{\rm Euler}+\frac12\log(1/\gamma)\). Indeed \(x\log x\) is bounded near zero and controlled by higher moments at infinity.
\end{statement}

The integer moment formula of Cao, Tang and Eisert~\cite[Theorem 2]{ref1} is
\[
\mathbb E X^l=(1+o(1))l!\gamma_n^{-l(l-1)/2}
\qquad(l\ge2\ \text{a fixed integer},\ \nu\to\infty).
\tag{3}
\]
They identify the candidate product, explicitly leave convergence undecided because of moment indeterminacy, and state the fractional-moment prediction for all \(\nu\to\infty\) as Conjecture S7, equation (S94)~\cite{ref1}. Equation (1) identifies an observable source of the lognormal variable on the \emph{same} probability space. Only the scalar exponential has to be recovered by determinacy. At \(\gamma=1\) the ordinary moment method already works. Their Theorem~1 relates collisions to the singlet weight and includes the bounded-block collision asymptotic. Theorem~3 gives the fractional upper estimate. Theorem~S8 and Corollary~S9 give free padding and the fractional law for concentrated profiles. We use their normalization in the four-mode setting.

The proof also works for products of arbitrary disjoint blocks of bounded size with definite local particle numbers, total filling one half, whenever (3) holds. Below we specify a condition without blocks.

\Needspace{6\baselineskip}
\section*{\texorpdfstring{2.\enspace An integration identity in the presence of the state}{2. An integration identity in the presence of the state}}\label{b2}

Fix \(l=0,1,2,\ldots\). In \((\bigwedge^k\mathbb C^n)^{\otimes l}\) take the cyclic irreducible summand \(V_l\) generated by \(v(P)^{\otimes l}\). It is the highest-weight summand of rectangular shape \((l^k)\), with projection \(\Pi_l\) and dimension \(d_l\). This follows from the unique tensor highest line. On \(V_l\) write
\[
B(F)=d_l\int F(P)|v(P)^{\otimes l}\rangle\langle v(P)^{\otimes l}|\,dP,
\qquad
\xi_l=\frac{\Pi_l\psi^{\otimes l}}{\|\Pi_l\psi^{\otimes l}\|}.
\]
Schur's lemma gives \(B(1)=I\), \(\|B(F)\|\le\|F\|_\infty\) by Cauchy--Schwarz, and
\[
\mathbb E_l F:=\frac{\mathbb E X^l F}{\mathbb E X^l}
=\langle\xi_l,B(F)\xi_l\rangle,\qquad
\|\Pi_l\psi^{\otimes l}\|^2=\mathbb E X^l\, d_l/D^l.          \tag{4}
\]
The zeroth tensor power is the trivial representation.

Realize the tensor copies as colors in the exterior algebra on \(\mathbb C^n\otimes\mathbb C^l\), with creation and annihilation operators \(c^\dagger_{ia},c_{ia}\). The order of the color factors fixes the identification. Operators of even degree in a single color act as usual without a sign on the other copies. For any matrix \(H\), let
\[
\widehat H=\sum_{ij,a} H_{ij} c^\dagger_{ia}c_{ja},\qquad
R_{ji}=\sum_a c^\dagger_{ja}c_{ia}-\tfrac l2\delta_{ij}I .
\]
These color sums preserve \(V_l\), and \(\|R_{ji}\|\le 3l/2\). For Hermitian \(H\) let \(D_H\) be the derivative upon moving the plane by \(e^{tH/2}\). Direct differentiation of the orthogonal projector gives
\[
D_H S=(H-SHS)/2 .
\]
For the projection onto the tensor line the derivative is its anticommutator with \(\widehat H/2\) minus \(l\operatorname{Tr}(PH)\) times the projection, by normalization. The scalar integration formula is
\[
\int D_H f\,dP=n\int \operatorname{Tr}((P-I/2)H) f\,dP .
\]
For a quick verification take the span of an \(n\)-by-\(k\) standard complex Gaussian \(Y\). Differentiating its transformed density gives \(\operatorname{Tr}(HYY^*)-k\operatorname{Tr}H\), with \(\mathbb E[YY^*\mid P]=nP\) by invariance and independence of the radius. Applying this to the product of a test and the tensor projector and complexifying in \(H\) yields
\[
(n+l)B(S_{ij}F)=
\{R_{ji},B(F)\}+2B(D_{E_{ji}}F),\qquad
2D_{E_{ji}}S_{uv}=\delta_{uj}\delta_{iv}-S_{uj}S_{iv}.          \tag{5}
\]
This identity keeps the state dependence linear and works for every input, including states with zero amplitudes. There is no differentiation of a log amplitude through a zero.

\Needspace{6\baselineskip}
\section*{\texorpdfstring{3.\enspace The trace expansion at fixed degree}{3. The trace expansion at fixed degree}}\label{b3}

Diagonalize \(A=\operatorname{diag}(a_i)\). For a monomial \(\prod_{h=1}^m T_{j_h}\) of total degree \(d=\sum j_h\), draw one directed polygon for each trace, with a factor \(a_i\) at each vertex and entries \(S_{ij}\) on successive edges. This includes loops and digons. Sum over all vertex labels in \([n]\). At each step choose the first still active edge in a fixed bookkeeping order. Formula (5) offers three operations, each with coefficient \(1/(n+l)\).

\itemline{\(\bullet\)}
Remove one edge and insert the anticommutator with its \(R\).
\itemline{\(\bullet\)}
Remove it and another active edge and identify their endpoints in opposite order by the two deltas.
\itemline{\(\bullet\)}
Keep both edges, exchange their heads and insert a minus sign.

The last operation does not reduce the degree. Stop any history upon its \((d+1)\)-st exchange. The number of histories for fixed \(d\) is bounded independently of \(n\), since there are at most \(d\) removals. The discarded terms have norm \(O_{d,l}(1/n)\) even after summing labels, by \(n^d\) for the sum, the bound on \(R\), and the norm bound for \(B\).

Consider a completed history with \(s\) single edges, \(p\) pairs and \(t\) exchanges. There are \(d=s+2p\) original vertices. In the graph of delta identifications every vertex has two slots, one incoming and one outgoing, and each paired slot is identified to one other slot. The unused slots are the ends of the \(s\) single edges. This remains true after exchanges, which permute the available ends. Thus the graph is a union of \(s\) paths (isolated vertices included) and some number \(c\) of closed components. A closed component on just one vertex gives \(\sum_i a_i=0\) precisely, since no generator depends on this label. Otherwise \(s+2c\le d\). After the identifications the operator norm of the summed term is bounded by
\[
O_{d,l}(n^{s+c-s-p-t})=O_{d,l}(n^{c-p-t}).
\]
The only terms of order one have \emph{no exchanges}, every path a single vertex and every closed component precisely two vertices.

Consequently every polygon is either all single edges or all paired edges. In the latter case vertex pairing is a fixed-point-free orientation-reversing identification carrying successor to predecessor and matching the edges. A polygon cannot match itself. With vertices modulo \(j\), an internal identification would be \(i\mapsto h-i\), which fixes a vertex if \(2i=h\bmod j\) has a solution and otherwise fixes an edge setwise. Both are forbidden. Two distinct polygons can match only if their lengths agree, in which case there are precisely \(j\) choices. The prescribed order of exposing edges counts each pairing once. Every matched pair contributes, up to \(1+O_{d,l}(1/n)\),
\[
j b_n^j.                              \tag{6}
\]

We next evaluate the surviving single polygons. Put
\[
Q_{ab}=\frac1n\sum_i a_i c^\dagger_{ia} c_{ib},
\qquad \mu_n=\frac1n\operatorname{Tr}(A\Gamma)=b_n/2 .
\]
The \(Q_{ab}\) have operator norms at most one. For a given selection of single polygons the leading operator on \(V_l\) is
\[
2^s \prod_{h\ {\rm single}}
(-1)^{j_h-1}\operatorname{Tr}_{l}(Q^{j_h})
+O_{d,l}(1/n).                          \tag{7}
\]
Here the matrix trace uses the color indices and the products are ordered operator products. To verify (7), expand each nested anticommutator into left and right multiplications. For the \(s\) labels of the single polygons the terms with any two equal cost \(O_{d,l}(1/n)\) after division by \(n^s\). On distinct labels only the length-one loops retain the scalar centering, whose unrestricted sum is zero. Each vertex receives one creation operator with the incoming color and an annihilation operator with the outgoing color. Reorder each product using the canonical anticommutation relations. Ignoring scalar contractions, permuting the creation labels relative to the annihilation labels has the signature of the product of the cyclic permutations. Reordering whole two-operator factors costs no sign. Any scalar contraction at a vertex removes both operators there, leaving its label free with weight \(a_i\), hence zero on unrestricted summation. Passing between distinct and unrestricted labels here costs \(O_{d,l}(1/n)\), by the same norm bound. This proves (7), including the factor \(2^s\) from the two sides of every anticommutator. Equivalently one may keep all repeated labels, discarding contractions between different formal vertices at that same cost.

\Needspace{6\baselineskip}
\section*{\texorpdfstring{4.\enspace Why the color matrices become scalars}{4. Why the color matrices become scalars}}\label{b4}

On the full degree-\(kl\) exterior space the color \(SU(l)\) invariant subspace is precisely \(V_l\). For example, expanding the character \(\prod_{i,a}(1+x_i y_a)\) by the dual Cauchy identity gives one summand for each partition and its transpose. Only a color rectangle \((k^l)\) has trivial \(SU(l)\) character, leaving the physical rectangle \((l^k)\). This is also the replica identification used in Cao, Tang and Eisert, discussion of Theorem 2~\cite{ref1}. Let \(C\) be the orthogonal projection onto this invariant space. In particular \(C\psi^{\otimes l}=\Pi_l\psi^{\otimes l}\). Products of the color traces in (7) commute with \(C\), because \(Q\) transforms by change of color basis.

We give the concentration argument since projecting onto an event of polynomially small weight could otherwise change the answer. Set \(v_l=\psi^{\otimes l}\). For bounded independent blocks of definite particle numbers, diagonalize the one-body matrix within each block. Then \(v_l\) is a product over blocks up to a fixed sign from reordering. The unnormalized \(n(Q_{ab}-\mu_n\delta_{ab})\) is a sum of centered even operators on individual blocks of uniformly bounded norm. The expectation of a product with any singleton block vanishes and operators on different blocks commute. Thus for every word of length \(h\ge1\) in the centered entries, in any order,
\[
\|(Q_{a_1b_1}-\mu_n\delta_{a_1b_1})\cdots
(Q_{a_hb_h}-\mu_n\delta_{a_hb_h})v_l\|
=O_{h,l}(n^{-h/2}).                       \tag{8}
\]
Indeed in the squared norm at most \(h\) distinct blocks occur. Constants may depend on the uniform bound on block size.

For a fixed product \(F\) of color traces let \(z\) be its value at \(Q=\mu_n I_l\). For every positive integer \(M\), (8) implies
\[
\langle v_l,[(F-z)^*(F-z)]^M v_l\rangle=O_{M,F,l}(n^{-M}).
\]
Every expanded word contains at least \(2M\) centered factors, so the same counting gives the stated power. The projection costs at most polynomially in \(n\). Indeed \(\mathbb E X^l\ge1\) for \(l\ge1\), and
\[
D^l/d_l=\prod_{a=0}^{l-1}
\frac{\binom nk}{\binom{n+a}k/\binom{k+a}k}=O_l(n^{l(l-1)/2})
\]
by the rectangular dimension formula. Since \(C\) commutes with \(F\), inserting it costs at most this factor in the normalized expectation of the positive power. Choose \(M>l(l-1)/2\) and apply the power mean inequality to conclude
\[
\|(F-z)\xi_l\|=o(1).                    \tag{9}
\]
The zeroth case has no single polygons. This argument needs no asymptotics for an oscillatory integral with insertions. More generally (8), or its scalar expectation version for all centered words, suffices in place of the block hypothesis.

Combining (6), (7) and (9), every single \(j\)-polygon gives \((-1)^{j-1}l b_n^j+o(1)\). The sum over partial pairings is the Gaussian moment formula. Thus for \(b_n\to b\in[0,1]\), even without (3), under the probability proportional to \(X^l\),
\[
(T_1,\ldots,T_J)\ \Longrightarrow\
(Z_j+(-1)^{j-1}l b^j)_{1\le j\le J},\qquad
\operatorname{Var}Z_j=j b^j .               \tag{10}
\]
All fixed joint moments converge, which suffices by Gaussian determinacy and tightness. This proves the signed shifts as well as the covariances. In particular the sign alternates even though the tilt is nonnegative.

\Needspace{6\baselineskip}
\section*{\texorpdfstring{5.\enspace Recovering a law that the moments alone do not determine}{5. Recovering a law that the moments alone do not determine}}\label{b5}\label{The-law165}

Take any joint subsequential limit \((X_*,(Z_j)_{j\ge1})\). Existence along subsubsequences follows by coordinate tightness and a summable allocation of tail probabilities. Formula (3) gives uniform integrability of each fixed power by using a higher integer. For any bounded continuous test of the first \(J\) traces, (4) and (10) identify the law of those traces weighted by \(X_*^l\). The density of a translated Gaussian therefore gives
\[
\mathbb E[X_*^l\mid Z_1,\ldots,Z_J]
=l!\exp\{l(l-1)v/2+lG_J-l^2 v_J/2\},
\quad G_J=\sum_{j\le J}(-1)^{j-1}Z_j/j,\quad v_J=\sum_{j\le J} b^j/j.
\]
Degenerate coordinates are omitted. Since \(b<1\), the sums converge almost surely and in \(L^2\) for \(G_J\), and \(v_J\uparrow v\). Martingale convergence gives, simultaneously for all integers \(l\),
\[
\mathbb E[X_*^l\mid (Z_j)_{j\ge1}]
=l!\big[\exp(G-v/2)\big]^l .                  \tag{11}
\]
Dividing by the indicated positive random scale gives the moment sequence \(l!\) conditionally almost surely. This determines the mean-one exponential, for instance by summing the nonnegative exponential series at \(0<t<1\). Its conditional law is constant. This proves both independence and uniqueness of the joint subsequential limit. Uniform integrability then proves (2).

A direct consequence for the original single output is
\[
\lim_{n\to\infty}\Pr(X>x)
=\mathbb E\exp[-x\exp(-G+v/2)],\qquad x>0 .
\]
For the normalized amplitude with an independent uniform phase, the corresponding conditional limit is a circular complex Gaussian of variance \(\exp(G-v/2)\). The phase is already uniform for an ordered Haar unitary frame by rotating one column. This is a statement about an output under a random circuit. The empirical distribution in a single circuit needs a separate argument.

\Needspace{6\baselineskip}
\section*{\texorpdfstring{6.\enspace The full Mellin law, including arbitrarily dilute profiles}{6. The full Mellin law, including arbitrarily dilute profiles}}\label{b6}

\par\Needspace{6\baselineskip}\place{The-law190}
\par\Needspace{5\baselineskip}\startresult{Theorem B}
Let \(\psi\) be a normalized exterior product of pure states on disjoint blocks of uniformly bounded size, each having a definite particle number. Allow arbitrary numbers \(k\) of particles and \(n\) of modes. Define \(X=\binom nk|\langle v(P),\psi\rangle|^2\) for a Haar \(k\)-plane and put
\[
\tau=\frac{k(n-k)}n,\qquad
\nu=\operatorname{Tr}\Gamma(I-\Gamma),\qquad
\gamma=\nu/\tau,\qquad c_z=z(z-1)/2 .
\]
As \(\nu\to\infty\), for every fixed real \(r>0\),
\[
\mathord{\displaystyle
\mathbb E X^r=(1+o(1))\,\Gamma(1+r)\,\gamma^{-c_r}.}   \tag{12}
\]
For four-mode products this is the full statement of Conjecture S7 for \(0<r<1\). The error is \emph{relative}, with no lower bound on \(\gamma\). The proof below does not require Theorem A. The additional information in A is the identification of the infinite sequence of signed traces on the original plane.
\end{statement}

The following consequences use only (12) and the proof.

\itemline{\(\bullet\)}
Whenever \(\gamma\to\gamma_0>0\), the product law in (1) with variance \(-\log\gamma_0\) holds for \(X\), even in \emph{total variation}. Fractional moments on an open interval determine the law by uniqueness of a bilateral Laplace transform on the positive part and total mass at zero. Tightness and uniform integrability follow from (12) at higher powers. For total variation, expose \(k-1\) columns of the Haar frame. Conditional on them the squared final linear functional has the law of a nonnegative scale times \(\mathrm{Beta}(1,n-k)\). The scale is almost surely positive by analyticity and nonvanishing. Hence \(X\) has a decreasing density. Interval averages from each side squeeze it at every positive continuity point of the continuous limiting density. Scheffé's lemma finishes the proof.
\itemline{\(\bullet\)}
If \(\gamma\to0\), the proof will also give
\[
\frac{\log X+\frac12\log(1/\gamma)}
{\sqrt{\log(1/\gamma)}}\Longrightarrow N(0,1).
\tag{13}
\]
This describes the typical output in the regime where \(X\to0\) in probability despite mean one.

\Needspace{6\baselineskip}
\subsection*{\texorpdfstring{6.1.\enspace Gaussian formulation and padding}{6.1. Gaussian formulation and padding}}\label{b7}\label{The-law214}

Let \(G\) be an \(n\)-by-\(k\) standard complex Gaussian matrix. Put
\[
Y=\frac{|\langle\psi,\bigwedge G\rangle|^2}{k!}.
\]
Here \(\bigwedge G\) is the wedge of the columns. By polar decomposition \(Y=XR\) in law with independent \(R=\det(G^*G)/(n)_{\downarrow k}\), writing \((n)_{\downarrow k}=n!/(n-k)!\). The successive squared projected lengths are independent unit-scale Gamma variables of shapes \(n,n-1,\ldots,n-k+1\). For fixed real \(z\),
\[
\mathbb E R^z=(1+o(1))\left(\frac n{n-k}\right)^{c_z},\qquad
\log\frac{\Gamma(j+z)}{j^z\Gamma(j)}=\frac{c_z}{j}+O_z(j^{-2}).    \tag{14}
\]
Indeed \(n-k\ge\nu\to\infty\), and \(k\ge\nu\) also. Thus our Gaussian target is \(\mathbb E Y^r\sim\Gamma(1+r)(k/\nu)^{c_r}\).

Adjoining empty modes leaves \(Y\) unchanged in law. Adjoining \(a\) frozen occupied modes multiplies it in law by an independent
\(\prod_{j=k+1}^{k+a}\mathrm{Gamma}(j,1)/j\), meaning a product of the individual normalized variables. Orthogonalize those \(a\) rows first in the enlarged Gaussian matrix and use independence and right invariance of the rest. This proves the identity at all powers. In particular one may always enlarge \(k\) past any fixed multiple of \(\nu\), with relative error \(1+O_r(1/k)\) on removing the explicit asymptotic factor \(((k+a)/k)^{c_r}\). For (13) in the dilute case no extra modes will be needed.

\Needspace{6\baselineskip}
\subsection*{\texorpdfstring{6.2.\enspace Integer input for bounded blocks}{6.2. Integer input for bounded blocks}}\label{b8}

We include the argument extending the integer input to the class of B. In the \(l\)-color model the squared projection norm in (4) is the integral over \(SU(l)\) of \(\prod_i f_i(g)\), where \(f_i\) is the coefficient of the local tensor power in its color rotation. The product factorization uses fixed local particle numbers. Set \(L=c_l\), and write \(\nu_i\) for the block defect. We claim
\[
\|\Pi_l\psi^{\otimes l}\|^2
\sim l!\left(\prod_{a=0}^{l-1}a!\right)\nu^{-L},
\qquad \mathbb E Y^l\sim l!(k/\nu)^L .                    \tag{15}
\]
For four-mode products this follows from (3), the rectangular dimension and (14). For general bounded blocks we detail why the leading integral is identical.

In a single local rotated copy \(a\), the particle number still has mean the original number, with variance
\[
\nu_i\left(1-\sum_b |g_{ab}|^4\right).
\]
To see this, the diagonal part of the color number operator acts as its mean on the product, while the transfers from \(b\) to \(c\ne b\) give orthogonal color-number sectors, each transfer vector of norm squared \(\operatorname{Tr}\Gamma_i(1-\Gamma_i)\) by the anticommutation relations. Number is bounded by the uniform block size. Since overlap with the original vector is bounded by the probability amplitude of its number sector, this gives
\[
|f_i(g)|\le\exp[-c\,\nu_i(l-\sum_{a,b}|g_{ab}|^4)] .
\]
The expression in parentheses vanishes precisely on phase-permutation matrices, and is comparable to squared distance there. Their determinant-one representatives fix the vector, including the sign from reordering occupied colors. In transverse coordinates \(g=e^{iH}\) near the diagonal torus with \(H\) off-diagonal Hermitian,
\[
f_i(g)=1-\nu_i\sum_{a<b}|H_{ab}|^2+O_l(\nu_i\|H\|^3).
\]
Indeed the linear term vanishes by color number, the squared generator norm is the sum over ordered transfers, and the absolute third-order remainder is bounded by a constant times the generator norm times its second moment. The norm bound uses the fixed block size. The same expansion holds near every phase-permutation component. The Haar density is smooth in transverse coordinates. Scaling by \(\nu^{-1/2}\) and applying the preceding Gaussian domination proves a universal positive leading constant times \(\nu^{-L}\). Identify the constant by using maximally active four-mode blocks in (3) and the dimension formula in \S4. Explicitly \(D^l/d_l\sim\tau^{L}/\prod_{a=0}^{l-1}a!\). This proves (15). One can also compute the constant independently. Quotient by the diagonal torus and sample the ordered lines successively. At the identity the chart of a uniform line in dimension \(j+1\) has density \(j!/\pi^j\) at the origin, by dividing independent complex Gaussians by the leading coordinate. Successive lines are uniform in the remaining orthocomplement. To first order the successive projective coordinates are the strictly lower triangular entries of \(iH\), since removal of previous columns changes the later line only in those earlier directions to first order. Thus the transverse real Jacobian there is one. The Haar density per component is \(\prod_{j=1}^{l-1} j!/\pi^L\). The transverse Gaussian integral is \(\pi^L\), and there are \(l!\) components. This gives (15) directly and recovers (3).

\Needspace{6\baselineskip}
\section*{\texorpdfstring{7.\enspace Dividing out one rectangular determinant}{7. Dividing out one rectangular determinant}}\label{b9}

Fix a large constant \(C>2\), let \(m=\lceil C\nu\rceil\), and use the preceding padding if necessary to arrange \(k>m\). All limits through \S10 are first taken at fixed \(C\). Use natural orbitals with occupations \(p_i\) in decreasing order. Write \(F\) for the first \(q=k-m\) orbitals and \(B\) for the others. Let
\[
h=\sum_{i\in F}(1-p_i),\qquad s=\sum_{i\in F}(1-p_i)^2,\qquad
H=\operatorname{diag}(p_i:i\in B),\qquad d=1+h/m .
\]
Then
\[
h\le\nu,\quad s\le\nu^2/m,\quad
\operatorname{Tr}H=m+h,\qquad
\beta=\operatorname{Tr}H^2/m=(m+2h-\nu-s)/m.                    \tag{16}
\]
Indeed total holes in the top \(k\) equal total occupations in the remainder. Bounding \(p_i\) from below by \(p_k\) on the first group and \(1-p_i\) by \(1-p_k\) on the rest proves the first bound. Each of the first \(q\) holes is at most \(\nu/m\) by order. The trace identities follow by subtraction.

Set
\[
L_F=\frac{\det(G_F G_F^*)}{(k)_{\downarrow q}},\qquad
U=Y/L_F,\qquad
d\mathbb P_r=\frac{L_F^r}{\mathbb E L_F^r}\,d\mathbb P
\]
for fixed real \(r\ge0\). Write \(A_F=k/m\). For every fixed real \(t\), including negative \(t\), eventually
\(\mathbb E L_F^t=(1+o(1))A_F^{c_t}\) by (14) applied to rows. A negative \(t\) will be used only on this rectangular factor with \(m\to\infty\).

\par\Needspace{5\baselineskip}\startresult{Lemma 1}
For every fixed integer \(l\ge1\),
\[
\mathbb E_r U^l=(1+o(1))l!\,a^l e^{c_l v},\qquad
a=d^{1-r},\qquad v=\log[(m/\nu)d^2].                       \tag{17}
\]
The estimates hold along arbitrary sequences of profiles. In particular the right side stays bounded at fixed \(C,l,r\), even when \(k/\nu\to\infty\).
\end{statement}

\par\noindent\textit{Proof.}\enspace 
Consider the \(l\)-th amplitude polynomial in \(G\). Its physical vector is proportional to \(\Pi_l\psi^{\otimes l}\). Its squared Gaussian norm is the same constant times the vector norm squared for every vector in \(V_l\), by invariance. Decompose on the \(F\) rows into Schur types with column heights \(q-h_1,\ldots,q-h_l\) in decreasing order, allowing zero heights. Integration with the extra radial density \(L_F^t/\mathbb E L_F^t\) multiplies each squared norm in this type by
\[
W_t(\mathbf h)=
\prod_{a'=1}^l\prod_{i=1}^{q-h_{a'}}
\frac{k+a'-i+t}{k+a'-i}
=(1+O_{t,l}(1/m))
\prod_{a'=1}^l\left(\frac{k}{m+h_{a'}}\right)^t.     \tag{18}
\]
For clarity, row polynomials on a \(q\)-by-\(k\) matrix decompose multiplicity freely under left and right unitary actions by the Cauchy formula. On each summand evaluate the invariant norm ratio on the product of leading minors with the given column heights. In row Gram--Schmidt a leading minor of height \(b\) factors into the first \(b\) row lengths and a minor of the orthonormal frame, independent of the triangular factor. Squared lengths are independent Gamma variables of shapes \(k-i+1\), shifted by \(t\) under the tilt. Their rising factorials give (18). Additional polynomial variables in the other rows are spectators. The error follows by summing the logarithm or the Gamma ratio estimate.

We record concentration of the shapes, also needed for the proof with additional observations. In the vector \(\xi_l\), with probability given by squared component norm, all \(h_{a'}=h+o(m)\) with exponentially small tails for any fixed relative tolerance \(\epsilon m\). Here are details ensuring that no polynomial in the possibly enormous \(k\) enters this assertion.

The restriction of \(V_l\) to \(F,B\) pairs the \(F\) type with the complementary \(B\) type of column heights \(m+h_l,\ldots,m+h_1\), once each. This can be seen in the exterior model because the two color representations must be dual up to the common determinant power \(k\), hence their highest weights are reversed complements. In that pair, the reduced color state of \(B\) is scalar on its color irrep by invariance. In particular its highest color weight has probability at least the reciprocal of the color dimension, bounded below by a fixed inverse polynomial in \(1+m+\max h_i\) by the Weyl formula.

For a direct concentration estimate, the number of particles in \(B\) in any one rotated color has expectation \(m+h\) in the unprojected product, is a sum of independent bounded-block observations and has variance \(O_l(m+h)\). Each summand is positive bounded with variance at most a constant times its mean. This remains true in every color basis. In the singlet projection, the tail probability is at most the maximum unprojected tail divided by the projection weight, by writing the projection as a Haar average and using the norm triangle inequality. Formula (15) costs only a polynomial in \(m\). Bernstein's inequality thus gives exponentially small probability of deviations of order \(m\), and exponentially decreasing tails for larger deviations. To apply the color dimension bound, first discard total \(B\) particle count greater than a sufficiently large constant times \(m\), using the same estimate for the sum of the color counts. Below that cutoff the dimension costs only a polynomial in \(m\). This proves the asserted concentration, with any fixed polynomial in \(1+\max h_i/m\) allowed in the tail.

Consequently the mean multiplier in (18) under the squared components of \(\xi_l\) is \((1+o(1))(k/(m+h))^{lt}\). Indeed the multiplier divided by this quantity is bounded by a fixed polynomial in \(1+\max h_i/m\). The normalized components after reweighting still have the same concentration. Now set \(t=r-l\). Combining (15), (18) and the two radial factors gives
\[
\mathbb E_r U^l
=(1+o(1))l!(k/\nu)^{c_l}
(k/m)^{c_{r-l}-c_r}\big(k/(m+h)\big)^{l(r-l)}.
\]
The exponent of \(k/m\) cancels precisely, giving (17). \(\square\)

\Needspace{6\baselineskip}
\section*{\texorpdfstring{8.\enspace The state on the remaining Gaussian columns}{8. The state on the remaining Gaussian columns}}\label{b10}

Choose an orthonormal basis of the kernel of the \(q\)-by-\(k\) matrix \(G_F\), measurably, and use it as the last \(m\) columns of a unitary change of column basis. Denote by \(Z\) the \(B\) rows of these last \(m\) columns after the change. Under \(\mathbb P_r\) this is a standard complex Gaussian matrix independent of \(G_F\) and of the other transformed \(B\) columns. A right unitary changes the amplitude by a phase. In this chart the homogeneous degree in \(Z\) is precisely \(m\) per copy, through a full \(m\)-column minor. Thus under
\[
d\mathbb P_{r,l}=\frac{U^l}{\mathbb E_r U^l}\,d\mathbb P_r
\]
the \(Z\) distribution is a mixture of squared holomorphic polynomials in the rectangular space \(V_l^{(m)}\) with \(m\) particles in each of \(l\) colors on \(B\), times standard Gaussian measure. Denote the resulting trace-one density on this space by \(\sigma_l\). The Gaussian polynomial norm is a fixed multiple of the physical norm. Conjugating coefficient conventions as needed only conjugates the density in the occupation basis. The following real diagonal tests are unchanged.

\par\Needspace{5\baselineskip}\startresult{Lemma 2}
On this exterior space define
\[
Q_{ab}^{H}=\frac1m\sum_{i\in B}p_i c^\dagger_{ia} c_{ib}.
\]
Every fixed product of these entries in the state \(\sigma_l\) has expectation equal, up to \(o(1)\), to the corresponding product of the scalar matrix entries \((\beta/d)\delta_{ab}\).
\end{statement}

\par\noindent\textit{Proof, identification of the reduced state.}\enspace 
Work in one shape component of \S7, writing \(\mu\) for the physical \(B\) partition with columns \(m+h_l,\ldots,m+h_1\) and \(b=|\mu|\). Before the new column split, take the reduced physical matrix of that component on \(S_\mu B\). The required operation on it is the isometric inclusion
\[
S_\mu B\ \longrightarrow\
S_{(l^m)}B\otimes S_\theta B,\qquad
\theta=(\mu_{m+1},\mu_{m+2},\ldots),          \tag{19}
\]
followed by tracing the second factor. Indeed the \(Z\) polynomials have type \((l^m)\). The remaining \(B\)-variable polynomial factors carry only type \(\theta\) when coupled back to \(\mu\), with multiplicity one because the skew diagram \(\mu/(l^m)\) is a translate of the straight diagram \(\theta\). This is the elementary straight-skew case of the Littlewood--Richardson rule~\cite{ref2}. The split is \(U(B)\)-equivariant. All remaining multiplicity variables, including the \(F\) variables, are integrated out. Distinct \(F\) types are orthogonal since the observable of \(Z\) used here is invariant under change of its column basis, hence depends on \(F\) only through its row space. Equivalently one can use the kernel basis chosen as a function of that row space. On a fixed type, invariance in the \(F\) rows makes the leftover inner product on the physical \(F\) factor scalar by Schur's lemma. The scalar is precisely the norm multiplier from (18). These facts prove the description for the mixture with weights of \S7.

Here is a useful realization of precisely the same channel. On the \(b\)-particle exterior space of \(B\otimes\mathbb C^l\), split off \(lm\) particles by the isometric exterior coproduct
\[
e_I\ \longmapsto\
\binom b{lm}^{-1/2}\!
\sum_{\substack{J\subset I\\ |J|=lm}}
{\rm sgn}(J,I\setminus J)\ e_J\otimes e_{I\setminus J}.
\tag{20}
\]
Project the first factor onto color singlets and normalize. On the \(\mu\) component, the squared norm of this map is scalar before normalization by physical and color equivariance. After projection the first factor is \(S_{(l^m)}B\). Equation (19) is the unique physical coupling, and the remaining color factor just carries the original color irrep up to a determinant twist. Thus tracing the remainder implements precisely (19), even with entanglement to the \(F\) factor. We justify below that the scalar is nonzero and large enough. One can obtain the multiplicity assertion directly by expanding the character of \(S_\mu(B_1\oplus B_2)\) in Schur functions. After taking out \((l^m)\), the skew character is \(s_\theta\).

\smallheading{Cost of the projected split.}
Suppose the color heights \(t_a=m+h_{l+1-a}\) differ from \(m+h\) by \(o(m)\). Evaluate the scalar squared norm on the highest physical and color vector, occupying the first \(t_a\) orbitals in each color. In (20) different retained subsets have orthogonal complementary vectors. The probability of precisely \(m\) selected per color is
\[
\frac{\prod_a\binom{t_a}m}{\binom{\sum t_a}{lm}}
=\exp[-o(m)] .                \tag{21}
\]
The exponential-scale identity follows from Stirling and continuity of the binary entropy, also at its endpoints. For each such selection the projection of the product of the \(l\) selected Slaters onto the singlets has squared weight at least \(m^{-O_l(1)}\). To verify this uniformly, restrict to the first \(M=\max t_a=O(m)\) orbitals. The singlet projection there is the Haar average of the \(l\)-fold Slater projector times its dimension \(d_l(M,m)\). For any fixed unit Slater \(u\), the mean log squared overlap with the Haar \(m\)-plane equals
\[
\sum_{j=1}^m\big[\psi_0(j)-\psi_0(M-m+j)\big]
=-\log\binom M m+O(\log(2m)),
\]
where \(\psi_0\) is the digamma function. This follows by subtracting the log volumes of Gaussian frames, and \(\psi_0(j)=\log j+O(1/j)\). Apply Jensen to the product of the \(l\) overlaps and use \(d_l(M,m)/\binom M m^l\ge m^{-O_l(1)}\) up to a constant by \S4. The inclusion of this smaller singlet space in the full one preserves the lower bound. Thus the projection in (20) costs at most \(\exp[o(m)]\) for the stated shapes.

\smallheading{Concentration before and after the split.}
Consider the unnormalized charge in one arbitrary unit color direction \(u\),
\[
D_u=\sum_{i\in B}p_i c^\dagger_{iu}c_{iu}.
\]
Before projection its mean is \(\operatorname{Tr} H^2=m\beta\). Its distribution has tails \(\exp[-c_\epsilon m]\) for deviations larger than \(\epsilon m\), uniformly in \(u\). The reason is again independent bounded blocks with variance sum \(O(m)\). The global color projection costs a polynomial by (15). We also need concentration within typical \(B\) shapes. The isotypic projector for \(B\) is a character average of the \(U(l)\) action on the \(B\) colors, because of the exterior decomposition. On the relevant shapes its character integral has absolute weight at most the square of its color dimension, polynomial in \(m\). The same concentration bound with polynomial losses therefore holds for the unnormalized projected vectors, since rotating \(B\) colors changes only the direction \(u\) in this test. Among \(O_l(m^l)\) relevant shapes we may drop those of normalized probability less than \(e^{-\sqrt m}\), even after the reweighting in (18). We may also restrict to \(\max|h_i-h|=o(m)\) by \S7, choosing a tolerance tending to zero sufficiently slowly. On this collection we still have exponential tails at every fixed tolerance for \(D_u\).

In a basis with \(u\) first, (20) followed by a measurement of the first-factor \(D_u\) selects \(lm\) entries without replacement from \(b\) numbers in \([0,1]\) for each occupation configuration. The assertion holds for superpositions since the pair of output configurations determines its union. The sum of the population is the original \(D_u\). The bounded sampling inequality, or the exposure martingale for a uniform subset, gives exponentially small tails about \(lm D_u/b\) at scale \(\epsilon m\). Since \(lm/b=1/d+o(1)\), the new charge divided by \(m\) concentrates at \(\beta/d\). The final singlet projection is another average over color rotations. The uniform exponential tail survives its \(\exp[o(m)]\) normalization from (21). This proves convergence in mean square in every direction, since \(\operatorname{Tr}H/m=d\) bounds the normalized charge. Polarizing with finitely many directions gives mean square convergence of every \(Q^H_{ab}\) to the claimed scalar. Uniform operator bounds and telescoping a product, applying Cauchy--Schwarz on the rightmost centered factor, complete the proof. \(\square\)

\Needspace{6\baselineskip}
\section*{\texorpdfstring{9.\enspace Wick traces see almost all the remaining fluctuation}{9. Wick traces see almost all the remaining fluctuation}}\label{b11}

For \(j\ge1\) set
\[
V_j=m^{-j}\sum_{i_1,\ldots,i_j\in B}\sum_{b_1,\ldots,b_j=1}^m
\prod_{a=1}^j p_{i_a}\;
:\prod_{a=1}^j Z_{i_a b_a}\overline Z_{i_{a+1} b_a}: ,
\qquad i_{j+1}=i_1 .                             \tag{22}
\]
Colons indicate \emph{joint} complex Gaussian Wick ordering of the entire polygon, excluding all internal contractions. Equivalently extract derivatives at zero from
\(\exp(\sum_{i,b}(u_{ib}Z_{ib}+v_{ib}\bar Z_{ib}-u_{ib}v_{ib}))\). These are real and invariant under right unitary changes of the \(m\) columns. In particular \(V_1=\operatorname{Tr}(HZZ^*)/m-\operatorname{Tr}H\).

\par\Needspace{5\baselineskip}\startresult{Lemma 3}
Along any subsequence on which \(d,\beta\) converge, under \(\mathbb P_{r,l}\) the limits of any finite collection of \(V_j\) are independent real normal variables with means and variances given by the limits of
\[
(-1)^{j-1}l(\beta/d)^j,\qquad j\beta^j.          \tag{23}
\]
For \(l=0\) read the means as zero.
\end{statement}

\par\noindent\textit{Proof.}\enspace 
We give the counting argument to address both growing dimension and the signed means. Under the Gaussian measure times one squared holomorphic polynomial \(f\) of the mixture in \S8, expand a product of Wick polygons. Any partial matching between an entry \(Z\) and a conjugate entry in \emph{different} polygons contributes its row and column deltas. The leftover entries differentiate the opposite holomorphic factors of \(|f|^2\). This follows by Gaussian integration by parts, or by multiplying the exponential generating functions for the separate polygons. In the latter argument the exponential cross terms generate all partial matches, while a simultaneous translation of \(f,\bar f\) generates the remaining derivatives.

Use a bipartite cycle for each polygon, alternating row and column vertices, with an incident \(Z\) and \(\bar Z\) at each. If the total length in row vertices is \(D'\) and there are \(e\) matches, each side has \(D'-e\) path components, counting isolated vertices, plus respectively \(u,v'\) closed components of delta identifications. Every closed component has at least two vertices, since matching within a polygon is forbidden. In particular \(u,v'\le e/2\). Each closed column contributes \(m\), and each row component contributes at most \(\sum_i p_i=O(m)\) in absolute summation. Each open column path has precisely one remaining \(Z\) and one remaining \(\bar Z\) at its ends, with a common column index. The sum on that index is handled inside the normalized Gaussian derivative inner product and costs only a bounded operator, as follows.

For the open paths let \(i_a,j_a\) be the row ends. Gaussian adjointness turns the inner product of derivatives into the matrix element of a normally ordered product
\[
\sum_{b_1,\dots,b_t}
Z_{j_1 b_1}\cdots Z_{j_t b_t}
\partial_{i_t b_t}\cdots\partial_{i_1 b_1}.       \tag{24}
\]
Depending on the convention for the ket it can be transposed throughout. On the rectangular polynomial space this is represented in the exterior model by
\[
\sum_{\alpha_1,\ldots,\alpha_t=1}^l
c^\dagger_{j_1\alpha_1}\cdots c^\dagger_{j_t\alpha_t}
c_{i_t\alpha_t}\cdots c_{i_1\alpha_1}.
\]
Indeed for \(t=1\) both are the row Lie action. Multiplying a normally ordered product by another generator gives the longer normally ordered product plus the same single-delta contractions in the two models because the two signs from passing a fermionic annihilator through creations and putting the annihilators in reverse order cancel. Induction proves the identity. Its norm is at most \(l^t\), independent of the number of rows and columns. This conversion applies to each term of the density mixture by linearity.

After normalization the bound is \(O(m^{u+v'-e})\). Equality of the exponent with zero requires all matches to be in two-cycles on \emph{both} sides. The incident entries at any matched vertex must therefore be matched to the same partner vertex. Following the alternating edges shows that a whole polygon is matched in reverse order to another of the same length, or is completely unmatched. A matched pair has \(j\) choices and contributes
\(j(\operatorname{Tr}H^2/m)^j=j\beta^j\).
For the unmatched polygons use (24) in the exterior model. All formally distinct row labels can be taken distinct at cost \(O(1/m)\) because \(\sum p_i=O(m)\) and \(0\le p_i\le1\). Reordering into pairs at each row vertex gives precisely the permutation sign \((-1)^{j-1}\) per polygon. Restoring the unrestricted sums at the same cost gives the products of \(\operatorname{Tr}_l((Q^H)^j)\) with these signs. Lemma 2 gives (23). These partial pairings are the full Gaussian moment formula, proving the lemma. \(\square\)

\Needspace{6\baselineskip}
\section*{\texorpdfstring{10.\enspace Relative error and the limiting law}{10. Relative error and the limiting law}}\label{b12}

Take any subsequential limits of the bounded parameters at fixed \(C\), retaining the notation \(d,\beta,a,v\) for their limits. Work under \(\mathbb P_r\). By (17), \(U\) is tight with all fixed positive powers uniformly integrable. Take a joint subsequential limit \(U_*,(Z'_j)\) with the observations (22). The \(Z'_j\) are the centered normals of (23). The same change-of-density argument as in \S5 gives
\[
\begin{aligned}
G'&=\sum_{j\ge1}\frac{(-1)^{j-1} Z'_j}{j d^j},
&w&=\operatorname{Var}G'=-\log(1-\beta/d^2),\\
M&=a\exp(G'-w/2),
&\mathbb E[U_*^l\mid(Z'_j)]&=l!\,M^l\,\exp(c_l\delta),
\qquad \delta=v-w.                      
\end{aligned}\tag{25}
\]
All parameters are finite at fixed \(C\). In fact (16) gives, before taking limits,
\[
\mathord{\displaystyle
v-w=\log\left(1+\frac{s}{\nu}
+\frac{h^2}{m\nu}\right)
\in[0,\log(1+2/C)].}                           \tag{26}
\]
In particular \(0\le\beta/d^2<1\) with a gap at each fixed \(C\).

Here one must avoid determining a distribution from a lognormal moment sequence even when its variance is small. The following elementary uniform argument gives the needed relative accuracy. Over all nonnegative random variables \(W\) having integer moments
\(l!\exp(c_l\delta)\) with \(0\le\delta\le\epsilon\), for fixed real \(r>0\),
\[
\sup_W|\mathbb E W^r-\Gamma(1+r)|\to0
\quad(\epsilon\downarrow0).
\]
Otherwise take a violating sequence. Tightness and uniform integrability of every fixed power follow from the higher integer moments. Every subsequential limit has moments \(l!\), hence is the mean-one exponential. This proves the uniform claim, also giving uniform convergence of the distribution functions to that continuous law.

Apply this to the \emph{conditional law} of \(W=U_*/M\) in (25), at almost every observation. Multiply by \(M^r\) before averaging. Even though the fluctuations of \(M\) grow as \(C\) grows, the conditional estimate gives the relative bound
\[
\mathbb E U_*^r=(\Gamma(1+r)+o_C(1))a^r e^{c_r w}
=(\Gamma(1+r)+o_C(1)) C^{c_r}.
\]
Here \(a=d^{1-r}\) cancels the factor \(d^{2c_r}\), and (26) bounds the effect of replacing \(w\) by \(v\). The error is uniform over every subsequential limit. Finally
\[
\mathbb E Y^r=\mathbb E L_F^r\,\mathbb E_r U^r.
\]
Divide by \((k/\nu)^{c_r}\), use \(m/\nu\to C\), and take \(C\to\infty\) \emph{after} the fixed-\(C\) limit superior and inferior. By the padding identity the resulting estimate is for the original \(k\) for every \(C\). This proves (12) by (14). The change of measure preserves the factor responsible for the vanishing fractional moment.

\Needspace{6\baselineskip}
\section*{\texorpdfstring{11.\enspace The two logarithmic laws at small defect density}{11. The two logarithmic laws at small defect density}}\label{b13}

For (13) use particle--hole duality if necessary to have \(k\le n/2\). Complementary Slater overlaps agree in absolute value under the Hodge map, the complementary plane is Haar, and the transformed input is again a product of the same block sizes, with complementary occupations. Thus \(n/(n-k)\le2\). Write \(V=\log(1/\gamma)\to\infty\). At any fixed \(C\), eventually \(k>m\) without padding.

Apply \S10 at \(r=0\). Then \(\log U/\sqrt V\to0\) in probability in the following precise two-limit sense. At each fixed \(C\) the upper tail follows from (17). The limit superior of the probability \(U\le e^{-\epsilon\sqrt V}\) is bounded by the largest atom at zero among subsequential limits, by the closed-set bound at each fixed small threshold. By (25) each such atom is bounded by the largest atom at zero in the uniform moment argument following (26), since \(M>0\). This bound tends to zero with \(C\). The centered log of \(L_F\), a sum of independent log Gamma variables, has mean before centering \(-\tfrac12\log(k/m)+O(1/m)\), variance \(\log(k/m)+O(1/m)\), and centered Gaussian limit after dividing by \(\sqrt V\). This follows directly from (14) at bounded complex arguments, since \(\log(k/m)=V+O_C(1)\). Also \(\log R=O_{\mathbb P}(1)\) by (14). Using \(\log X=\log L_F+\log U-\log R\), first at fixed \(C\) and then letting \(C\) grow, proves (13).

Under the \emph{probability-weighted} law \(X\,d\mathbb P\) the following limit has the opposite center.
\[
(\log X-V/2)/\sqrt V\Longrightarrow N(0,1).     \tag{27}
\]
Indeed (12) is uniform on every compact subinterval of \(r>0\). Take any sequence of exponents converging to a positive value, use (18) uniformly for the resulting bounded \(t\), the same shape estimates, and uniform integrability at a larger integer in \S10. The conditional uniform moment argument likewise holds for converging positive exponents. Consequently (12) at \(r=1+t/\sqrt V\) gives convergence of the moment generating function of the centered variable to \(e^{t^2/2}\). The same argument under the density \(X^r/\mathbb E X^r\) at any fixed \(r>0\) gives center \((r-1/2)V\).

\Needspace{6\baselineskip}
\section*{\texorpdfstring{12.\enspace A typical individual circuit}{12. A typical individual circuit}}\label{b14}

Let \(U_0\) be a single Haar mode transformation and \(p_x=|\langle x,\bigwedge^k U_0\,\psi\rangle|^2\) over the \(D\) occupation outcomes in the fixed-number sector. Put \(X_x=Dp_x\). Write \(F\) for the uniform empirical law over \(x\), and \(F^{\rm mass}\) for the law giving outcome \(x\) weight \(p_x\).

\par\Needspace{6\baselineskip}\place{The-law461}
\par\Needspace{5\baselineskip}\startresult{Theorem C}
In the setting of Theorem B the following hold in probability over \(U_0\).
\end{statement}

\itemline{1.}
If \(\gamma\to\gamma_0>0\), the empirical distribution functions of \(X_x\) converge uniformly to that of \(E\exp(G-v/2)\), with \(v=-\log\gamma_0\). With probability weights the limit is its size-biased law. This gives the whole limiting fraction of heavy outputs simultaneously at every threshold.
\itemline{2.}
If \(\gamma\to0\), the empirical distribution functions of \((\log X_x+V/2)/\sqrt V\) with uniform weights and \((\log X_x-V/2)/\sqrt V\) with probability weights both converge uniformly to the standard normal CDF \(\Phi\).
\itemline{3.}
For each fixed \(0<r\le2\), and also for every fixed \(r>2\) at positive limiting density,
\[
D^{-1}\sum_x X_x^r=(1+o_{\mathbb P}(1))
\Gamma(1+r)\gamma^{-c_r}.   \tag{28}
\]
In these ranges the relative convergence is in mean square. Relative convergence in $L^1$ also holds for $2<r<1+\sqrt{2}$ at vanishing density. In the dilute regime let \(K_\alpha\) be the smallest number of outcomes whose total probability reaches a fixed \(0<\alpha<1\). Then
\[
\mathord{\displaystyle
\log(K_\alpha/D)=-V/2+\Phi^{-1}(\alpha)\sqrt V+
o_{\mathbb P}(\sqrt V).} \tag{29}
\]
Thus probability and count select opposite centers. All entries here come from the same circuit.

\par\noindent\textit{Proof.}\enspace 
For a Hermitian mode generator \(J\), the variance in the input satisfies
\[
{\rm Var}_\psi(\widehat J)\le C_0\|J\|_{HS}^2 .
\]
Indeed within-block centered terms are independent across blocks, and their local norms are bounded by a block-size constant times the corresponding Hilbert--Schmidt norm. An off-diagonal block sends the vector to the sector with a specified ordered pair of changed particle counts. These sectors are orthogonal to each other and to the original count sector. Each such operator has norm bounded by a constant times the Hilbert--Schmidt norm of that block by the bounded number of entries. Summing squared bounds proves the estimate.

For a smooth scalar test \(f\), differentiate the empirical average \(F(f)=D^{-1}\sum f(X_x)\) along \(U_0 e^{itJ}\). Subtract the mean generator, which changes only global phase. Cauchy--Schwarz gives
\[
\|\nabla F(f)\|^2\le4C_0 D^{-1}\sum_x X_x |f'(X_x)|^2 .
\]
\par\Needspace{6\baselineskip}\place{The-law488}
The Haar Poincaré inequality from the log-Sobolev bound, Meckes and Meckes, Theorem 15~\cite{ref3} therefore gives
\[
{\rm Var}\,F(f)\le \frac{C_1}{n}
\mathbb E[X|f'(X)|^2].     \tag{30}
\]
One may work on \(SU(n)\), since the common phase cancels. The mean of \(F(f)\) is precisely the single-output expectation by permutation invariance.

For \(r\ge1/2\) approximate \(x^r\) by \((x+\epsilon)^r\) at zero. Equations (30) and (12) bound the relative variance by \(O_r(n^{-1}\gamma^{-(r-1)^2})\), interpreting the zeroth moment as one. This tends to zero through \(r=2\) since \(n\gamma\ge4\nu\to\infty\). For \(0<r<1/2\), take \(\epsilon=1/n\). The uniform error in the test is at most \(n^{-r}\), and \(x|(x+\epsilon)^{r-1}|^2=O_r(n^{1-2r})\). Both errors vanish in relative mean square because \(2r>r(1-r)\). This proves (28).

For the additional range truncate $x^r$ smoothly above $T=\exp((r-1/2+\eta)V)$, keeping it unchanged below $T$ and making it constant above $2T$, with derivative bounded by $C_r x^{r-1}$. The relative mean of the discarded part tends to zero by the tilted log limit in \S11. By (30) the relative variance of the truncation is at most
\[
 C_r\frac{T^{r-1}}{n\,\mathbb E X^r}
 =O_r\left(n^{-1}\exp\{[(r-1)^2/2+(r-1)\eta]V\}\right).
\]
For the indicated $r$ choose $\eta>0$ so the bracket is less than one. Since $V\le\log n$, this proves the $L^1$ assertion.

For positive limiting density use smooth compactly supported tests of \(X\) and \(X f(X)\) in (30), with total mass one and the limits in Theorem B. In the dilute case use compactly supported smooth tests \(g\) of the corresponding centered log variables. For uniform count the right side of (30) is \(O_g(e^{V/2+O_g(\sqrt V)}/(n V))=o(1)\) since \(V\le\log n\). For probability weight the function \(xg((\log x-V/2)/\sqrt V)\) has bounded derivative and \(\mathbb E X=1\). Equations (13) and (27) identify the limits. Approximation and a finite grid of quantiles of the continuous limiting law upgrade these statements to uniform convergence of CDFs in probability. They do not assert total variation convergence of a discrete histogram to a continuous law.

Finally set \(z=\Phi^{-1}(1-\alpha)\). Above the threshold \(e^{V/2+(z-\epsilon)\sqrt V}\) the mass eventually exceeds \(\alpha\) with high probability, and the count is bounded by \(D\) divided by this threshold. Above \(e^{V/2+(z+\epsilon)\sqrt V}\) the mass falls short of \(\alpha\) by a fixed positive amount with high probability. Reaching that mass requires at least a fixed positive multiple of \(D\) divided by the latter threshold. Letting \(\epsilon\downarrow0\) proves (29). \(\square\)

\Needspace{6\baselineskip}
\section*{\texorpdfstring{13.\enspace Entangled inputs and the replica-sector question}{13. Entangled inputs and the replica-sector question}}\label{b15}

The independence restriction on the input blocks can be removed. We give details since extensive one-body defect alone does not suffice for arbitrary entanglement. Cao, Tang and Eisert, following (S104)~\cite{ref1} ask for a correlation hypothesis that gives the replica-sector estimates beyond product states.

\par\Needspace{6\baselineskip}\place{The-law506}
\par\Needspace{5\baselineskip}\startresult{Theorem D}
All of Theorems A, B and C, in their respective filling and density ranges, including (15) at every fixed \(l\), hold for
\[
\psi=(\bigwedge^k U_1)\,\mathcal V\,|s_0\rangle,
\]
where \(|s_0\rangle\) is a definite occupation string, \(\mathcal V\) consists of a uniformly bounded number of layers of disjoint fermionic gates on uniformly bounded numbers of modes, each preserving particle number, and \(U_1\) is any deterministic mode unitary. The gates may couple different blocks in successive layers. There is no restriction on the geometry of the mode pairs and no lower bound on the defect density for (12). In particular, at half filling the Porter--Thomas law is reached for this class when \(\nu/N\to1\) with \(4N\) modes. Equation (15) gives the sector weight in (S104) in precisely that regime.
\end{statement}

The final mode unitary can be absorbed by Haar invariance, rotating the traces in A at the same time. We drop it in the proof. Locality below refers to the fermionic algebra on specified sets of modes. An even gate commutes with operators on disjoint modes. Thus each backward cone and each forward cone has at most a constant number of sites, and a site belongs to at most a constant number of cones. Constants below may depend on the depth, the gate bound and the fixed number of replicas.

\Needspace{6\baselineskip}
\subsection*{\texorpdfstring{13.1.\enspace A global bound on the replica integral}{13.1. A global bound on the replica integral}}\label{b16}\label{The-law514}

Write \(v=\psi^{\otimes l}\), \(\mathcal W=\mathcal V^{\otimes l}\), and let \(R(g)\) mix the \(l\) colors identically at every physical mode. Prepare the replicated occupation string, apply \(\mathcal W^\dagger R(g)\mathcal W\) and measure all occupations. The probability of precisely the initial string equals \(|\langle v,R(g)v\rangle|^2\). Let \(p_j^{\rm err}\) be the error probability of individual bit \(j\). Because the circuit has bounded forward and backward cones, the bits have a dependency graph of bounded degree \(\Delta\), joining intersecting backward cones. Entire families with disjoint cones are independent in the input occupation state, by factorization of even operators. A proper coloring has a class of total error probability at least \(\sum_j p_j^{\rm err}/(\Delta+1)\). Therefore
\[
|\langle v,R(g)v\rangle|^2
\le\exp[-\sum_j p_j^{\rm err}/(\Delta+1)].
\]
On the other hand the variance of particle count in each color is unchanged by \(\mathcal W^\dagger\). The transfer calculation in \S6.2 holds for a general pure fixed-number state since its copies are independent before mixing. Summed over the colors this variance is \(\nu(l-\sum |g_{ab}|^4)\). Using the dependency graph, Cauchy--Schwarz on adjacent covariances and \({\rm Var}(\text{bit }j)\le p_j^{\rm err}\), the variance sum is at most \((\Delta+1)\sum_j p_j^{\rm err}\). Hence
\[
|\langle v,R(g)v\rangle|
\le\exp[-c\,\nu(l-\sum |g_{ab}|^4)].            \tag{31}
\]
This estimate makes the integration outside the replica peaks uniform even if the number of modes is much larger than the defect.

\Needspace{6\baselineskip}
\subsection*{\texorpdfstring{13.2.\enspace The local limit at each replica peak}{13.2. The local limit at each replica peak}}\label{b17}

Fix off-diagonal Hermitian \(H_0\) on the colors. The generator of \(R(e^{itH_0})\) is a sum over sites of even bounded local Hermitian operators. Its mean in \(v\) is zero and its variance is precisely
\(\sigma^2=\nu\sum_{a\ne b}|(H_0)_{ab}|^2\).
Conjugate by \(\mathcal W\) and call the resulting generator \(K\). Its summands have bounded supports, norms and overlap degree. The reference vector is the product occupation vector \(\Omega\). We prove the connected cumulant bound
\[
|\kappa_j(K)|\le C_{j,H_0}\sigma^2,\quad j\ge2,    \tag{32}
\]
which uses the variance in place of the system size.

Regard \(\Omega\) as a vacuum by exchanging creation and annihilation at initially occupied sites. Normal order each local summand in these variables. Remove its scalar, the scalars summing to zero. Combine identical pure creation monomials and their adjoints globally. The other terms have at least one annihilator and one creator and kill the vacuum from either side. All terms remain even. There are only a bounded number of terms through any site, each with bounded coefficient, since the original supports and overlaps are bounded. If \(u_I\) are the combined pure creation coefficients, then
\(\sum_I|u_I|^2=\|K\Omega\|^2=\sigma^2\) by orthogonality.

Expand the cumulant by the usual set-partition formula for the scalar moments, keeping the original order within each block of positions. For a specified ordered tuple of terms its contribution vanishes if the intersection graph of supports is disconnected. Terms from different components commute and all their ordered submoments factor, so Möbius inversion gives zero. In each nonzero product of submoments the first term of the whole tuple must be a pure annihilation and the last a pure creation, by considering their own submoments. Every connected tuple of a fixed length containing a specified first term has boundedly many choices, by the bounded degree, and likewise for the last. Bound the two endpoint coefficients by \(|u_I u_J|\le(|u_I|^2+|u_J|^2)/2\) and all others by constants. This proves (32), allowing repeated supports.

By the moment method \(K/\sqrt\nu\) has the Gaussian limit with variance \(\sum_{a\ne b}|(H_0)_{ab}|^2\), with the zero case immediate. In particular its characteristic function at one tends to \(\exp(-\sum_{a<b}|(H_0)_{ab}|^2)\). Phase-permutation matrices of determinant one still fix the replicated string state \(v\) because each copy has the same fixed particle number. Thus the local color-rotation coefficient has precisely the scaling limit of \S6.2 at every peak. Bound (31) allows dominated convergence in the same transverse coordinates. This proves (15) for the entangled class, with the same constant.

\Needspace{6\baselineskip}
\subsection*{\texorpdfstring{13.3.\enspace Quadratic observables in arbitrary orbital bases}{13.3. Quadratic observables in arbitrary orbital bases}}\label{b18}

The color tests in \S\S4, 7 and 8 involve natural orbitals which can be nonlocal. A separate estimate is needed. For any one-particle matrix \(J\) on the replicated modes, let \(D_J\) be its second quantization minus its mean in \(v\). There are constants \(C_2,B_0\ge1\) such that for all \(a\ge1\),
\[
\|D_{J_1}\cdots D_{J_a}v\|
\le (C_2 a^{B_0})^a\prod_{b=1}^a\|J_b\|_{HS}.          \tag{33}
\]
Indeed conjugate to the reference vacuum. Each transformed single creation or annihilation operator is an odd polynomial supported in its bounded backward cone. After normal ordering the quadratic expression and removing its scalar, all terms have bounded degree and the sum of squared coefficients is at most \(C_3\|J\|_{HS}^2\). To check the last assertion, a pair of disjoint cones contributes only monomials meeting both cones by oddness. A specified nonconstant monomial can then arise from only boundedly many pairs, since each of its sites lies in boundedly many cones. For intersecting cones one site of the nonconstant monomial determines a bounded list for one cone and that cone has boundedly many neighbors. Each individual pair has a bounded expansion on its support. Cauchy--Schwarz proves the coefficient bound. The constant term has already been subtracted.

On a sector with \(b\) vacuum excitations an operator
\(\sum_{I,J} a_{I,J} c_I^\dagger c_J\) of fixed creation and annihilation degrees \(p,q\) has norm at most
\[
\sqrt{\binom bq\binom{b-q+p}p}\ \|a\|_{HS}
\]
when \(b\ge q\), and is zero otherwise. This follows by first collecting all \(q\)-fold annihilations, applying the coefficient matrix, then the adjoint of collecting the \(p\)-fold annihilations. The squared norm of the collection map is its binomial count. The degrees are bounded and each application increases excitation number by a bounded amount. Iteration proves (33).

For Hermitian \(J\) with squared Hilbert--Schmidt norm \(O(m)\), Markov applied to (33) gives
\[
\Pr_v(|D_J|>x\sqrt m)\le C_4\exp(-c_4 x^{1/B_0}),\qquad x\ge1. \tag{34}
\]
This is a spectral probability in the vector \(v\). Choose the moment index a small fixed multiple of \(x^{1/B_0}\), rounding down when large. The same bound holds uniformly in all color directions. For \S4 use (33) at fixed order and \(\|A\|_{HS}\le\sqrt n\) to get (8). At one copy and order one it gives precisely the variance estimate of \S12.

\Needspace{6\baselineskip}
\subsection*{\texorpdfstring{13.4.\enspace Keeping track of the small projections}{13.4. Keeping track of the small projections}}\label{b19}

For \S7 the \(B\)-particle number in one color has a projector of possibly enormous rank, so its Hilbert--Schmidt norm cannot simply be replaced by \(\sqrt m\). We give the needed refinement to (33). For a centered Hermitian quadratic observable with coefficient operator norm bounded by one, the combined \emph{pure creation} coefficients after conjugation have squared sum equal to its variance. For the number in \(B\) we can bound that variance by \(O(m+h)\) as follows.

Let \(P_0\) project onto the \(B\) modes of one unit color direction. Denote the conjugated original annihilators by \(b_i=\mathcal W^\dagger c_i\mathcal W\), and put \(\zeta_i=\sum_j(P_0)_{ij}b_j\Omega\). Then
\[
\sum_i\|\zeta_i\|^2=\langle v,\widehat P_0 v\rangle=m+h.
\]
The nonvacuum part of \(\sum_i b_i^\dagger\zeta_i\) has squared norm at most a constant times this sum. Indeed each \(\zeta_i\) is a superposition of nonempty excitation sets, each contained in some single cone. A nonempty output set either meets the cone of \(i\), determining a bounded list of such \(i\), or lies outside it. In the second case the original excitation set must meet that cone, since the odd \(b_i^\dagger\) cannot act on a local vacuum and leave that vacuum unchanged. The original set also contains the nonempty output outside the cone. Hence the cone containing the original set meets the output and intersects the cone of \(i\), again leaving boundedly many \(i\). All sets in this argument have bounded size. Apply Cauchy--Schwarz at each nonempty output and use \(\|b_i^\dagger\|\le1\). This proves the variance bound.

We need the high moments too. For completeness, after normal ordering \(\sum_{ij}(P_0)_{ij}b_i^\dagger b_j\), every mixed coefficient matrix (at least one annihilation and one creation) has bounded \emph{operator norm}, uniformly in rank. Here are details of the bound.

\itemline{\(\bullet\)}
Terms from intersecting cones have a bounded number of contributions in every nonempty row and column of the coefficient matrix, since either index set contains a site that determines one cone up to bounded multiplicity, and the two cones intersect. The entries are bounded.
\itemline{\(\bullet\)}
For disjoint cones there are no contractions. Separate the finitely many local degrees and keep the two local lists of creation indices and the two local lists of annihilation indices separately before merging them. The merging or unmerging maps have bounded norm, since a bounded-size list has only boundedly many splittings and all signs have modulus one. If each local term is pure, a mixed product has one pure creator and one pure annihilator. Its matrix is the product of two bounded sparse local coefficient matrices with the matrix of \(P_0\) restricted to disjoint pairs between them. The latter has bounded norm because removing intersecting pairs subtracts a matrix with bounded row and column sums.
\itemline{\(\bullet\)}
If one local term is mixed, label the piece by its cone index \(i\), interchanging roles if needed. For that fixed \(i\) the second local coefficient array is a linear combination with coefficients from a row or column of \(P_0\). Its squared Euclidean norm is bounded, since the row or column has norm at most one and each nonempty local monomial occurs in boundedly many cones. The piece thus has bounded Hilbert--Schmidt norm. Both its input and its output indices contain a nonempty list from cone \(i\). In the separated lists each input or output can belong to only boundedly many such \(i\). Cauchy--Schwarz on the output supports followed by bounded overlap of the input supports bounds the sum in operator norm.

In the collection-map estimate of \S13.3 one can use the coefficient operator norm in place of its Hilbert--Schmidt norm, by the same factorization. The pure terms are bounded there using the variance just proved. Consequently (33) for the centered number in \(B\) holds with \(O(\sqrt m)\) per factor, even for \(\dim B\gg m\). The same applies to any color direction. For the \(H\) test, (33) already suffices since \(\operatorname{Tr}H^2\le m+h\).

Now use (34) for the number and \(H\) tests, enlarging \(B_0\) to handle both. The shape proof in \S7 gives concentration of all \(h_i\) within \(m^{1/2+\eta}\) of \(h\) for any fixed \(\eta>0\), with tails smaller than every inverse polynomial. The color dimension and radial multipliers cost only polynomials, also for the far tail by summing (34) over successive multiples of \(m\). For the projected split in \S8 we only need fixed relative accuracy for the charge. Before any small projections the failure probability is at most \(\exp[-c_\epsilon m^\alpha]\) for \(\alpha=1/(2B_0)\). Discard shapes of probability below \(\exp[-m^{\alpha/2}]\) instead of the cutoff there. Take \(\eta<\alpha/4\).

One endpoint of (21) needs care. When \(h\ll m\), an entropy estimate involving \(1/h\) need not give an exponent of order \(m^{2\eta}\). We avoid that loss by a refined charge estimate for the \emph{differences} of color counts, as follows.

In the \emph{global singlet} the total number in every color direction is precisely \(k\). Thus \(N_{B,u}-m\) there is the \emph{hole count in \(F\)} in the same direction. Apply the proof above to the hole annihilators (the original creators) and the conjugated projector onto \(F\) in any color direction. Its mean number of holes in the unprojected input is \(h\), so (33) now costs only \(O(\sqrt{1+h})\) per factor. These estimates are uniform under the color rotations in the global projection. We may therefore restrict further to
\[
|h_i-h|\le \sqrt{1+h}\,m^\eta
\]
at a loss tending to zero. For a precise bound on (21), put \(f(x)=(m+x)\log(m+x)-m\log m-x\log x\), with \(0\log0=0\). Up to \(O_l(\log m)\) the negative log of the probability is \(lf(\bar h)-\sum_i f(h_i)\), where \(\bar h\) is the average of the \(h_i\). If \(h\ge 16m^{2\eta}\) the second derivative is bounded in magnitude by \(O(1/h)\) over the relevant interval, giving \(O_l(m^{2\eta})\). Otherwise all \(h_i=O(m^{2\eta})\) and the crude bound is \(O_l(m^{2\eta}\log m)\). In either case this is \(o(m^\alpha)\). The polynomial cost of the remaining color projection does not change that conclusion. The fixed-tolerance tail for the \(H\) test, including sampling without replacement, therefore still tends to zero. This proves Lemma 2 for the entangled class. All other steps in \S\S6--12 now apply. \(\square\)

An arbitrary final mode rotation can be very nonlocal. The bounded-depth hypothesis concerns the preparation before that rotation. There is no assumption of independent occupation outcomes, no claim for arbitrary growing preparation depth in this theorem, and no sampling or relative probability evaluator follows from these probability laws.

\Needspace{6\baselineskip}
\section*{\texorpdfstring{14.\enspace Increasing preparation depth at extensive defect}{14. Increasing preparation depth at extensive defect}}\label{b20}

There is also a growing-depth extension in the regime \(\nu\ge c n\) for some fixed \(c>0\). Form the undirected graph on the physical modes joining two outputs of \(\mathcal V\) if their backward circuit cones intersect. Form the analogous graph on input sites by intersecting forward cones. Write \(D_0\) for the largest closed neighborhood size in either graph, including the mode itself.

\par\Needspace{6\baselineskip}\place{The-law604}
\par\Needspace{5\baselineskip}\startresult{Theorem E}
Suppose the input has the form in D but now allow the depth to grow, provided
\[
D_0^7\log n=o(n),\qquad \nu\ge cn .
\]
Then (15), (12), the positive-density total variation and individual-circuit conclusions of B and C, and the half-filling joint limit A still hold in their respective ranges. For example in a one-dimensional nearest-neighbor geometry \(D_0=O(1+\text{depth})\). The condition is a sufficient range, without a claim of optimality.
\end{statement}

\par\Needspace{6\baselineskip}\place{The-law610}
\par\noindent\textit{Proof.}\enspace 
For the echo circuit \(\mathcal W^\dagger R(g)\mathcal W\), a measured bit at input site \(i\) after undoing the preparation depends on input sites in the union of backward cones of all output sites whose cones contain \(i\). It is convenient to distinguish the sizes of neighborhoods in this reversed geometry. Let \(M\) be the zero-one incidence matrix of output cones versus input sites. The output graph is the support of \(MM^\top\), while the one-step input graph is the support of \(M^\top M\). The following estimate uses the geometry more directly to avoid assuming these degrees coincide.

An output bit of the echo depends only on its closed input neighborhood, across all \(l\) colors. Hence its dependency graph has degree \(O_l(D_0^2)\). The proof of (31) bounds the modulus by \(\exp[-c_l^{\prime\prime}\nu(l-\sum |g_{ab}|^4)/D_0^4]\). In particular outside transverse balls of radius \(c' D_0^{-3/2}\) about the phase-permutation tori, the integral is \(O(\exp[-c'' n/D_0^7])=o(n^{-c_l})\), where in the power \(c_l=l(l-1)/2\).

Inside the balls take off-diagonal \(H_0\) of Hilbert--Schmidt norm one, and write the rotation as \(e^{itH_0}\) after removing the phase-permutation component. The site summands of the generator commute, being even operators on distinct modes before conjugation. Their joint spectral law has a dependency graph of closed degree at most \(D_0\) by disjoint backward cones. The dependency graph cumulant estimate, Méliot and Nikeghbali, Theorem 4.12~\cite{ref4} gives
\[
|\kappa_j|\le n(2D_0)^{j-1} C_l^j j^{j-2}.
\]
The cumulant series for the log characteristic function therefore converges for \(|t|\le c_l'/D_0\), with the identity there obtained by exponentiating the series at zero and analytic continuation. The real part has no odd powers. For \(|t|\le c'D_0^{-3/2}\) the sum from the fourth term on in that real part has magnitude \(O_l(nD_0^3 t^4)\). Taking \(c'\) sufficiently small leaves the bound \(-\nu t^2/4\) for the real part including the quadratic term. At \(t=O(n^{-1/2})\) the whole remainder from the cubic onward is \(O_l(D_0^2/\sqrt n)=o(1)\). Thus the same localized Gaussian integral proves (15).

For the charge test \(J=\Gamma\) or \(2\Gamma-I\), every off-diagonal entry outside the output graph vanishes because two odd operators with disjoint backward cones have zero joint expectation in the occupation input. Write \(\sum J_{ij}c^\dagger_{ia}c_{jb}\) as a sum over \(i\), grouping the entire row together. Each row term is bounded by one in operator norm by the anticommutation relations and the row Euclidean norm. Center the terms. A term is supported on its closed output neighborhood, so two groups of terms factor in the input if their centers are separated by graph distance greater than three. For the squared norm of a centered word of length \(h\) in the normalized charges, only tuples of \(2h\) row terms with no isolated vertex contribute. Counting connected components gives the bound
\[
O_{h,l}((D_0^3/n)^h).
\]
Indeed with \(u\le h\) components choose roots in at most \(n^u\) ways and successive neighbors in at most \(O_h((D_0^3)^{2h-u})\) ways. The same high-power argument of \S4 absorbs every fixed polynomial projection cost. This proves A at half filling.

For general filling use \S\S7--10 with \emph{no pivot rows}, \(m=k,\ h=s=0,\ H=\Gamma,\ L_F=1\). There is no split to estimate. The preceding charge argument applies with normalization \(k\asymp n\), and immediately gives Lemma 2 on the original replica singlet. Now \(\beta=1-\nu/k\), \(v=\log(k/\nu)\), and \(\delta=0\) in (26). The exponential law follows conditionally precisely as in \S5, and (14) proves (12). Subsequence arguments cover varying positive densities. The single-output total variation assertion follows as before.

For the individual-circuit claims, consider the covariance matrix of the ordered bilinears \(c_i^\dagger c_j\). Its entries are bounded by a constant. For fixed \(i,j\) the covariance with \(c_u^\dagger c_v\) vanishes if the groups have disjoint backward cones, and also if one of the four sites is isolated from all the others and occurs just once, by oddness. Thus at least one of \(u,v\) belongs to the neighborhoods of \(i,j\), and the other must belong to the neighborhoods of \(i,j\) or that first site. There are \(O(D_0^2)\) possibilities, including coincidences. The row and column sum bound gives \(O(D_0^2)\|J\|_{HS}^2\) in \S12. Hence (30) has factor \(O(D_0^2/n)\), tending to zero. For the powers below \(1/2\) use cutoff \(D_0^2/n\) there, since all target moments now stay bounded away from zero. This proves the theorem. \(\square\)

\Needspace{6\baselineskip}
\section*{\texorpdfstring{15.\enspace The determinantal comparison at each outcome}{15. The determinantal comparison at each outcome}}\label{b21}

The signed traces in \S1 have a determinantal counterpart. It leads to a pointwise comparison at the \emph{same} circuit and outcome. Use \(A=2\Gamma-I\) and \(S=2P-I\) at any filling. Define
\[
\begin{gathered}
B_k=[z^k]\det(I-\Gamma+z\Gamma),\\
q(P)=\frac{\det((I-\Gamma)(I-P)+\Gamma P)}{B_k}
=\frac{2^{-n}\det(I+AS)}{B_k},\qquad Q=Dq(P).
\end{gathered}\tag{35}
\]
For a circuit the \(P\)'s are the occupation planes pulled back through the mode unitary. Write \(p_x=X_x/D,\ q_x=Q_x/D\).

\par\Needspace{6\baselineskip}\place{The-law642}
\par\Needspace{5\baselineskip}\startresult{Theorem F}
In all the input classes of B, D and E, with \(\nu\to\infty\) and in the specified ranges, the likelihood ratio obeys
\[
\frac{p(P)}{q(P)}=\frac XQ
\Longrightarrow {\rm Exp}(1).       \tag{36}
\]
Here \(p(P)=|\langle v(P),\psi\rangle|^2\) means the probability of the Slater line. The limit in (36) holds both for a uniform outcome and for an outcome sampled from \(q\). Under sampling from \(p\) it is \({\rm Gamma}(2,1)\). \emph{All three CDF conclusions hold in probability for a single Haar circuit}, uniformly in the threshold. In particular
\[
\mathord{\displaystyle \frac12\sum_x|p_x-q_x|\longrightarrow\frac1e,
\qquad \sum_x \sqrt{p_x q_x}\longrightarrow\frac{\sqrt\pi}{2}}
\tag{37}
\]
in probability. At positive limiting density the single-output joint limit in Haar probability is
\[
(Q,X/Q)\ \Longrightarrow\
(\exp(G-v/2),E),\qquad v=-\log\gamma_0,      \tag{38}
\]
with the two factors independent. At half filling the Gaussian in (38) is precisely the trace series in Theorem A. Thus a known function of the one-body matrix and the measured plane removes a possibly diverging log fluctuation. Natural occupations zero or one require no series truncation.
\end{statement}

\Needspace{6\baselineskip}
\subsection*{\texorpdfstring{15.1.\enspace Probability and evaluation of the comparison distribution}{15.1. Probability and evaluation of the comparison distribution}}\label{b22}

In natural orbitals take independent Bernoulli bits with probabilities \(p_i\) and condition on having \(k\) ones. Write \(w_I\) for the probability of the resulting subset. The event has positive probability since its mean is the integer \(k\). Then
\[
q(P)=\sum_{|I|=k}w_I\,|\langle e_I,v(P)\rangle|^2 .
\tag{39}
\]
Indeed choose a unitary frame \([U,V]\) of the plane and its complement. Multiplying the numerator matrix in (35) by that frame yields \([\Gamma U,(I-\Gamma)V]\). Expand in complementary minors and use the complementary-minor identity for a unitary matrix. This proves (39), positivity, and normalization over all outcomes of each circuit. For Haar inputs almost surely all \(q_x>0\). Conditioning in (39) is essential. The marginals of the selected subset need not equal \(p_i\) after conditioning.

This is a fixed-size determinantal sampling law, related to Kulesza and Taskar's \(k\)-DPPs~\cite{ref5}. There is a direct polynomial evaluator and sampler including the singular cases. For the mode unitary \(U_0\), its probability generating polynomial is
\[
\sum_x q_x\prod_{i\in x} z_i
=\frac{[t^k]\det(I-\Gamma+t\Gamma U_0^*\operatorname{diag}(z)U_0)}
{B_k}.                                     \tag{40}
\]
Expand the determinant in the eigenbasis and apply Cauchy--Binet. For specified exclusions put \(z_i=0\), for specified inclusions put all their \(z_i=u\), and for free sites put \(z_i=1\). Extract the coefficient of \(u\) to the number of inclusions. This evaluates each successive conditional probability by bivariate interpolation of degrees at most \(n\), using polynomially many determinants. With rational real and imaginary parts the determinants and coefficients have polynomial bit lengths by clearing denominators and the determinant bound. Sampling from this law with no rounding by fair bits uses expected polynomial time, for example by rejection from the next power of two to draw uniformly below each rational denominator.

\Needspace{6\baselineskip}
\subsection*{\texorpdfstring{15.2.\enspace The two replica moments of the comparison law}{15.2. The two replica moments of the comparison law}}\label{b23}

We give the proof in the same Gaussian frame as \S\S6--10. Set \(Y_q=RQ,\ U_q=Y_q/L_F\). Both \(Y\) and \(Y_q\) use precisely the same radial variable \(R\) and pivot \(L_F\). Under the measure \(\mathbb P_r\) of \S7, for \(l=1,2\),
\[
\mathbb E_r U_q^l=(1+o(1))\,a^l e^{c_l v},            \tag{41}
\]
and under the further tilt by \(U_q^l\) the observations (22) have precisely the shifts (23).

To prove this, first note \(B_k\sim(2\pi\nu)^{-1/2}\). In Fourier inversion for the centered sum, the characteristic function has modulus bounded by
\(\exp[-2\nu\sin^2(t/2)]\), by the Bernoulli product formula. The log characteristic function near zero is \(-\nu t^2/2+O(\nu |t|^3)\), since the third derivatives there are bounded by a constant times the individual variances. Rescaling gives the claim. Thus conditioning one or two subsets costs only a polynomial in \(\nu\).

For \(l=1\), (39) gives expectation one for \(Y_q\). For \(l=2\), take independent subsets \(I,J\) of that law. The projection of \(e_I\otimes e_J\) onto the two-color singlets has squared norm \(1/(b+1)\), \(b=|I\setminus J|\). Indeed jointly occupied sites contribute determinant one to the color matrix coefficient and singly occupied sites contribute \(|g_{11}|^{2b}\) altogether, with \(|g_{11}|^2\) uniform on \([0,1]\) for Haar \(SU(2)\). The Gaussian fourth moment for a single Slater is \(k+1\) by its square Gaussian determinant. Hence
\[
\mathbb E Y_q^2=(k+1)\mathbb E[(1+b)^{-1}]
\sim k/\nu .
\]
Before conditioning, \(b\) is a sum of independent bits of total mean \(\nu\). Bernstein concentration survives the polynomial conditioning cost. This proves the asymptotic including the relative error in the reciprocal. In particular the averaged projection weight costs only \(O(\nu)\).

To see why the trace calculation carries over, replace the vector before the singlet projection by the incoherent mixture of one or two independently selected Slaters. Prior to conditioning on the two counts this is a product over sites of \emph{identical Bernoulli occupations in each color}. The mixed state is color-rotation invariant at each site. For every unit color direction the \(B\)-number and the \(H\)-charge therefore have means \(m+h,m\beta\) and the same uniform exponential concentration at scale \(m\) as in \S7. Conditioning on the copy counts costs at most \(B_k^{-l}\) for any positive test because the unconditioned density is diagonal and the restriction deletes positive summands. Projecting onto the singlets costs at most the reciprocal of the averaged weight just computed, together with the uniform color-average bound of \S7. More explicitly, for a positive tail projector \(T\) and an average \(C\) of color rotations, \(\operatorname{Tr}(T C\rho C^*)\le\sup_g\operatorname{Tr}(T R(g)\rho R(g)^*)\) by convexity of the squared Hilbert--Schmidt norm. The character projector has the same bound with its polynomial factor. These arguments apply to the mixture before normalizing, so there is no need to bound the inverse weight of each pair separately. Equations (18)--(24) are linear in the unnormalized projected density. It follows that the same shape and charge proof, now with the factor \(l!\) replaced by one for \(l=1,2\), gives (41) and (23). In E one simply uses \(m=k\) as in \S14.

\Needspace{6\baselineskip}
\subsection*{\texorpdfstring{15.3.\enspace Conditional identification of the ratio}{15.3. Conditional identification of the ratio}}\label{b24}\label{The-law697}

At fixed \(C\) take a joint subsequential limit \(U_*,U_{q,*},(Z'_j)\). In passing the second moment of \(U_q\) to a limit we will need only an upper bound. Its first moment is uniformly integrable by (41), and for the second moment use truncation from below against bounded nonnegative continuous tests of any finite list of the traces. The translated Gaussian density and then the martingale limit of \S10 give
\[
\mathbb E[U_{q,*}\mid(Z'_j)]=M,\qquad
\mathbb E[U_{q,*}^2\mid(Z'_j)]\le M^2 e^\delta.                   \tag{42}
\]
The inequality for finite lists passes to all traces by convergence of conditional expectations. Consequently \(U_{q,*}/M\) tends to one in conditional mean square as \(C\to\infty\), uniformly in the observed traces. Equation (25) shows that \(U_*/M\) tends to an exponential in conditional law, with the same uniformity. No independence within this pair is needed. For each fixed ratio threshold \(t>0\), the event \(U_*\le tU_{q,*}\) is squeezed by the thresholds \(t(1\pm\epsilon)\) on \(U_*/M\) at a conditional probability cost at most \((e^\delta-1)/\epsilon^2\). These bounds also handle a possible atom at zero or on the boundary by using closed and open event bounds in the subsequence passage. Under weighting by \(U_{q,*}\), replace \(U_{q,*}/M\) by one in conditional \(L^1\) before the squeeze. Under weighting by \(U_*\), use the bounded conditional second moment of \(U_*/M\) to discard the exceptional set and use exponential size bias. After averaging, \(\mathbb E M=a\). The first moments of both variables pass to the limit by (17) and (41).

Take \(r=0\) for the uniform outcome. For weighting by \(Q\) or \(X\) take \(r=1\) and then weight by \(U_q\) or \(U\) respectively, since \(L_F U_q=RQ,\ L_F U=RX\), and the common \(R\) is independent of the frame, of mean one. The ratio in every case is identically \(X/Q\). If padding was used, the extra occupied rows contribute the \emph{same} factor and the same residual Gaussian frame to both amplitudes squared by (39), and the conditional subset includes the frozen modes with certainty. The original ratio and its two weighted laws are therefore preserved. This proves the three single-output limits in (36).

At positive density we can first pass to the particle--hole complement so \(k\le n/2\), which also complements (39), then take \(m=k\). Thus \(d=1\) in the notation of \S7, \(\delta=0\) and \(Y_q\) converges jointly with the ratio to the lognormal variable of log variance \(\log(k/\nu)\) in the limit, independently of the exponential. By (14), along a subsequence with \(n/(n-k)\) converging, \(\log R\) tends to a normal with variance \(\lim\log(n/(n-k))\) and mean minus half that variance. It is independent of the entire pair \((Q,X/Q)\). Dividing joint characteristic functions in the log coordinate by its nonvanishing Gaussian limit gives (38). The remaining variance is \(\lim\log(\tau/\nu)\).

For the specific identification with the trace series in A, use the angular calculation \S\S2--5 with the one-copy mixture in (39). The required centered charge concentration in (7) follows from the conditioned Bernoulli law. Thus \(\mathbb E[Q_*\mid (Z_j)]=\exp(G-v/2)\) in every joint limit. Its second moment is at most \(e^v\) by (41) and (14), precisely the squared norm of this conditional expectation, so equality forces \(Q_*=\exp(G-v/2)\). This identifies the same factor on the original plane.

\Needspace{6\baselineskip}
\subsection*{\texorpdfstring{15.4.\enspace One circuit and distance}{15.4. One circuit and distance}}\label{b25}

For a differentiable test \(f\) with compact support on \([0,\infty)\), the function \((p,q)\mapsto q f(p/q)\) has bounded partial derivatives \(f'(p/q)\) and \(f(p/q)-(p/q)f'(p/q)\) on the positive quadrant. It extends Lipschitz continuously to the boundary. The \(L^1\) derivative of \(p=(p_x)\) along a mode generator \(J\) is bounded by twice its input standard deviation, by Cauchy--Schwarz as in \S12. This is \(O(\|J\|_{HS})\) in B and D and \(O(D_0\|J\|_{HS})\) in E. For \(q\) use its mixture (39), each constituent Slater satisfying the same estimate with constant two by the projection variance formula \(\operatorname{Tr}(P J(I-P)J)\le\|J\|_{HS}^2\). Poincaré therefore makes the \(q\)-weighted empirical test concentrate about its mean. The \(p\)-weighted case follows by replacing \(f(t)\) with \(tf(t)\). This proves both weighted empirical claims by the same continuous-CDF grid argument as in \S12.

For the uniform empirical test, replace \(f(X_x/Q_x)\) by \(f(X_x/\max(Q_x,\epsilon))\), with \(\epsilon=n^{-3/4}\). Where its derivatives are nonzero, \(X_x\le C_f\max(Q_x,\epsilon)\). Hence the squared gradient estimate (30) for two variables has right side bounded by a constant times \(1/(n\epsilon)\) in B and D and \(D_0^2/(n\epsilon)\) in E. In E take \(\epsilon=n^{-1/2}\) instead. To see the two-variable estimate, apply Cauchy--Schwarz separately to the two derivatives with weights \(X_x,Q_x\), averaging the second over the Slater mixture before applying Cauchy--Schwarz. The derivative bounds use \(X_x|\partial_X f|^2+Q_x|\partial_Q f|^2\le C_f'/\epsilon\). The discarded uniform fraction is negligible in expectation, since
\[
\Pr(Q\le\epsilon)\le\Pr(X\le K\epsilon)
+\Pr(X/Q>K)
\]
for every \(K>0\). The first term tends to zero for fixed \(K\) by (13) with \(V\le\log n\) in the dilute regime, and by the positive-density limit otherwise. The second is made small by increasing \(K\) using (36). This proves the uniform empirical conclusion as well.

Under \(q\)-weight the total variation is the mean of \((1-X/Q)_+\), which tends to \(\int_0^1(1-t)e^{-t}\,dt=1/e\). The square-root test is uniformly integrable since the mean of \(X/Q\) under \(q\) is one in every circuit. This proves the second limit of (37).

Two consequences follow.

\itemline{\(\bullet\)}
In the dilute regime the distance of \(p\) from uniform tends to one, by Theorem C and \(D^{-1}\sum_x\min(1,X_x)\to0\). Nonetheless the explicitly samplable \(q\) has distance tending to \(1/e\). It captures the large change of scale that the uniform law misses.
\itemline{\(\bullet\)}
For a fixed multiplier \(a_0>0\) and relative tolerance \(0<\epsilon<1\), the limiting fraction of uniformly chosen outputs where \(a_0 q_x\) is within relative error \(\epsilon\) of \(p_x\) is
\[
e^{-a_0/(1+\epsilon)}-e^{-a_0/(1-\epsilon)} .
\]

\setcounter{section}{15}
\section{What the second moment determines}\label{collision}
The preceding proof identifies a comparison distribution whose construction uses only the one-body density. It also gives a criterion for the moment formula that allows arbitrary entanglement. In this section $\psi$ is any unit vector in $\bigwedge^k\mathbb C^n$ and $\nu\to\infty$. We use the notation of Theorem B.

\place{theoremG}
\startresult{Theorem G}
For every such sequence
\[
 \liminf \gamma\,\mathbb E X^2\ge 2.
\]
If $\gamma\,\mathbb E X^2\to 2$, then
\[
 \mathbb E X^r\sim\Gamma(1+r)\gamma^{-c_r}
 \quad\text{for every fixed }0<r\le2.                              \tag{43}
\]
In particular, if $\gamma\to\gamma_0>0$, then $X$ converges in total variation to the product in Theorem B. For each $r>2$ there exist states with $\gamma\to1$ and $\mathbb E X^2\to2$ for which $\mathbb E X^r\to\infty$.
\end{statement}

The key is to leave one Gaussian column free. Its squared amplitude has a conditional exponential law. The lower bound comes from projecting the conditional mean onto a function of the natural occupations. At equality the error in this projection is small in mean square. When $k/\nu$ is large the mean square itself diverges. We shall remove the large factor before using this information at other orders.

\subsection{The last column}
\place{proofG}
Use the variables $Y,Y_q$ of \S15 in the same Gaussian matrix. The subscript denotes the probability law (39). Let $S,S_q$ be their conditional means given the first $k-1$ columns. Then
\[
 \mathbb E Y^r=\Gamma(1+r)\mathbb E S^r,\qquad r>0,                \tag{44}
\]
since the amplitude is linear in the independent last column. For a Slater $I$ the conditional mean $S_I$ is the average, over $i\in I$, of the squared minors on $I\setminus i$ in those first columns, divided by $(k-1)!$. This follows by expansion along the last column. In particular for two Slaters and $b=|I\setminus J|$,
\[
 \mathbb E S_I S_J\ge\frac{k}{b+2}.
\]
Indeed the sets after deletion have directed difference at most $b+1$, so the two-Slater formula in \S15.2 applies in degree $k-1$.

In $\mathbb E SS_q$ we can average $\psi$ over diagonal phases, since $S_q$ is unchanged. Thus $I$ has the squared occupation coefficients of $\psi$ as its law, with marginals $p_i$, and the independent $J$ has law $w$ from (39). Before conditioning the Bernoulli subset $J$, the sum $\sum_{i\in J}p_i$ has mean $\sum p_i^2$ and variance at most $\nu$. Conditional on size $k$ the mean differs by at most $O(\nu^{3/4})$ by Cauchy--Schwarz and the estimate of $B_k$. The same estimates apply if $I$ also has law $w$. For this last assertion let $p'_i$ denote the conditional marginals. Then $k-\sum (p'_i)^2\le k-2\sum p_ip'_i+\sum p_i^2$. Thus in both calculations $\mathbb E b\le \nu+o(\nu)$. Jensen's inequality and \S15.2 give, with $K=k/\nu$,
\[
 \mathbb E SS_q\ge (1-o(1))K,\qquad
 (1-o(1))K\le\mathbb E S_q^2\le\mathbb E Y_q^2\sim K .
\]
Consequently $\mathbb E S^2\ge(1-o(1))K$. This proves the lower bound by (14) and (44), since $\mathbb E R^2\sim n/(n-k)$ and $K(n-k)/n=1/\gamma$. When $\gamma\mathbb E X^2\to2$, orthogonal projection and the same estimates give
\[
 \mathbb E(S-Y_q)^2
 =\mathbb E(S-S_q)^2+\mathbb E(Y_q-S_q)^2=o(K).                  \tag{45}
\]

For later use, for every one-body matrix as above, independently of $\psi$,
\[
 \mathbb E Y_q^r\sim K^{c_r},\qquad 0<r\le 2.                     \tag{46}
\]
The proof of (41)--(42) for the Bernoulli mixture only used its occupations, $0\le p_i\le1$, $\sum p_i=k$ and $\nu\to\infty$. For $r<2$ the second moment in (41) permits passage to each subsequential limit in the $r$th moment. By (42), conditionally, $U_{q,*}/M$ has mean one and variance at most $e^\delta-1$. Its $r$th moment tends uniformly to one as $C\to\infty$, by the power mean inequality and continuity in $L^2$. Multiplication by $M^r$ gives (46) as in \S10, with no factorial. At $r=2$ use \S15.2 directly. If $K$ stays bounded, (45) now gives (43) by (44) and (14). It remains to consider $K\to\infty$.

\subsection{Changing the volume bias}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\definecolor{cool}{RGB}{24,82,130}\definecolor{warm}{RGB}{169,72,21}
\fill[cool!15](0,1.5) rectangle (3.7,3.85);
\fill[warm!13](4.6,0) rectangle (5.05,3.85);
\draw[thick] (0,0) rectangle (5.05,3.85);
\draw (0,1.5)--(4.6,1.5) (3.7,1.5)--(3.7,3.85);
\draw[warm,thick] (4.6,0)--(4.6,3.85);
\draw[densely dotted,cool] (.32,3.56)--(2.23,1.73);
\foreach \x/\y in {.32/3.56,.94/2.97,1.6/2.34,2.23/1.73}
 \fill[cool] (\x,\y) circle (1.65pt);
\node[cool] at (2.4,3.15) {$A_0$};
\node at (1.85,4.2) {$k-m$};
\node at (4.12,4.2) {$m-1$};
\node at (4.84,4.2) {$1$};
\node[rotate=90,warm] at (4.825,1.92) {last column};
\node at (1.85,.75) {remaining rows};
\node[rotate=90] at (-.28,2.67) {$k-m$};
\node at (2.53,-.63) {Gaussian matrix in the singular bases};
\begin{scope}[shift={(7.65,2.28)},x=3.02cm,y=1.08cm]
 \fill[cool!10] plot[domain=1:2,samples=36](\x,{\x*(\x-1)/2}) -- (1,-1)--cycle;
 \draw[-{Stealth}] (.94,0)--(2.23,0) node[right] {$r$};
 \draw[-{Stealth}] (1,-1.3)--(1,1.56) node[above right] {exponent};
 \draw[thick,cool] plot[domain=1:2.13,samples=40](\x,{\x*(\x-1)/2});
 \draw[thick,warm] (1,-1)--(2.13,1.26);
 \draw[dashed,gray](1,1)--(2,1)--(2,0);
 \node[left] at (1,1) {$1$};\node[left] at (1,-1) {$-1$};
 \node[below left] at (1,0) {$1$};\node[below] at (2,0) {$2$};
 \node[cool] at (1.45,.8) {$c_r$};\node[warm] at (1.65,-.57) {$2r-3$};
 \fill (2,1) circle (1.7pt);
 \node at (1.6,-2.69) {Relative decay for $1<r<2$};
\end{scope}
\end{tikzpicture}
\caption{The determinant weight uses the blue rectangle after rotating the first $k-1$ columns. Its singular values occupy the dotted diagonal. At right, the gap $c_r-(2r-3)$ makes the discarded moments summable over dyadic ranges of hole counts.}
\end{figure}

Take $m=\lceil C\nu\rceil\le k$ with $C>2$ fixed. This time use the first $k-m$ rows of just the first $k-1$ columns, calling this rectangle $A_0$. Put
\[
 L=\det(A_0 A_0^*)/(k-1)_{\downarrow k-m},\quad
 d\mathbb P^{[a]}=L^a\,d\mathbb P/\mathbb E L^a,\quad 0\le a\le2 .
\]
Thus $L$ is known before exposure of the last column. Formula (14) gives $\mathbb E L^t\sim(k/m)^{c_t}$ uniformly for bounded real $t$. Under bias $2$, (45) gives
\[
 \mathbb E^{[2]}\big|(S-Y_q)/L\big|^2=o(1)                      \tag{47}
\]
where here the limit is in $n$ for fixed $C$. We next compare biases $a$ and $2$.

Write $Y'=\|f\|^2$ for a normalized squared amplitude as in \S6.1 or a sum of such squares, absorbing square roots of weights in the entries of $f$. We include subnormalized states. We always take $m\ge2$. Let $w_0=\mathbb E Y'$ and let $h_0$ be the weighted mean number of holes in the first $k-m$ orbitals, before dividing by $w_0$.

\startresult{Lemma 4}
There is a coupling of the two biases, with a common independent last column, under which the normalized amplitude vectors $T_a=f/\sqrt L$ and $T_2=f/\sqrt L$, with an immaterial common phase convention for each vector, satisfy
\[
 \mathbb E\|T_a-T_2\|^2\le C_0(w_0+h_0)/m                         \tag{48}
\]
for a numerical constant $C_0$. If the input uses only Slaters with at most $j$ holes among the first $k$ orbitals, then for $l=1,2$
\[
 \mathbb E^{[a]}(Y'/L)^l
 \le C_1(1+(j+1)/m)^{2l}(m/k)^{c_l}\mathbb E(Y')^l.              \tag{49}
\]
\end{statement}

\begin{proof}
Order the eigenvalues $x_i$ of $A_0 A_0^*$ increasingly. Under bias $a$ their density on the ordered positive chamber is proportional to
\[
 \prod_i x_i^{m-1+a}e^{-x_i}\prod_{i<j}(x_j-x_i)^2 .
\]
Indeed successive squared row lengths have shapes $k-i$, and the triangular off-diagonal coordinates are independent standard complex Gaussians. In Cholesky coordinates $D=TT^*$ the volume factor is $\prod_i 2T_{ii}^{2(k-m-i)+1}$ by taking the columns in turn. Dividing gives the determinant power $m-1$ before biasing. The differential in the two real angular coordinates of each eigenvector pair contributes $(x_j-x_i)^2$.

The eigenvectors are Haar and independent of the eigenvalues, by unitary invariance. These eigenvalues can be coupled in increasing order of the bias, coordinate by coordinate. For clarity, densities of this Vandermonde form with arbitrary positive integrable one-variable weights having finite polynomial moments on a common half-line are positively associated. Prove this by induction on the number of variables, starting with the scalar covariance inequality. Given the least coordinate $u$, the remaining density has the same form with the weight multiplied by $(x-u)^2$ and restricted to $x>u$. Raising $u$ to $v$ reweights it by a product of increasing functions $\mathbf1_{x>v}(x-v)^2/(x-u)^2$. By induction this increases expectations of increasing functions. The conditional covariance formula proves association, first for bounded tests and then by truncation. The likelihood ratio for the larger bias is also increasing. Couple the least coordinates by the same uniform quantile, then proceed conditionally, since the increased cutoff and bias again have increasing likelihood ratio.

Use common eigenvectors in this coupling. By a common choice of coordinates in the first $k-1$ columns, write $A_0=U\operatorname{diag}(\sqrt{x_i})[I\ 0]$. This choice uses only the singular frames, and the remaining entries are still independent standard Gaussians. In the normalized amplitude divide each of the first $k-m$ columns by its $\sqrt{x_i}$. Each term now has an eigenvalue factor $\prod_{i\in J}x_i^{-1/2}$, where $J$ consists of the columns that use entries below the rectangle. Different $J$ are orthogonal in expectation over those entries, by column phases. The coefficients after taking out these factors are common to both biases. Since the factors decrease, $(b-c)^2\le b^2-c^2$ for $b\ge c\ge0$ bounds the discrepancy by the difference of the two mean squares, itself at most the difference for biases $0$ and $2$.

To calculate that difference use (18) on $A_0$ with column count $k-1$. In a one-copy term let $b$ be the number of unused rows of the rectangle. The two mean-square multipliers on the original norm are, by telescoping,
\[
 \frac{m+b-1}{m-1},\qquad \frac{m}{m+b} .
\]
Indeed $\mathbb E L^2=k/m$ and $\mathbb E L^{-1}=(k-1)/(m-1)$. The mean of $b$ before normalization is at most $h_0+w_0$, because the final column uses at most one extra row. This follows also by diagonal phases and expansion along that column. Their difference proves (48).

For (49) expand $(Y')^l$ as squared norms of products of $l$ amplitudes. A row type on the rectangle has at most $l$ columns, since each row occurs at most $l$ times. Including empty columns, the sum of its missing heights is at most $l(j+1)$ by the degree in the rectangle. The radial multiplier in (18) with $t=a-l$ is therefore at most a constant times $(k/m)^{lt}(1+(j+1)/m)^{2l}$. Multiplying by $\mathbb E L^{a-l}/\mathbb E L^a$ gives (49) since $c_{a-l}-c_a+l(a-l)=-c_l$. This calculation also applies to the empty rectangle, with $L=1$.
\end{proof}

\subsection{The relative error}
Apply (48) both to $Y$ and to the vector of minors giving $Y_q$. In each case $w_0=1$, $h_0=O(\nu)$ by (16), with the conditioning error bounded by the same variance argument as for (45), now applied to holes. For $0<r\le1$, the $2r$th moment of the difference in (48) is $O(C^{-r})=o(C^{c_r})$ as $C\to\infty$.

For $1<r<2$ we claim, in the order of limits $n\to\infty$ and then $C\to\infty$, that for either $Y'=Y,Y_q$,
\[
 \mathbb E^{[r]} (Y'/L)^r-\mathbb E^{[2]} (Y'/L)^r
       =o(C^{c_r}).                                                \tag{50}
\]
Here and below the assertion means that the limit superior of the absolute error divided by $C^{c_r}$ goes to zero. We detail the truncation since an estimate in the original fourth moment alone would lose a power of $k/\nu$.

Decompose the amplitudes by the number $j$ of holes in the top $k$ orbitals. Write $P_M$ for the multiplier which equals one through $j=M$, decreases linearly to zero at $2M$ and vanishes thereafter. It is twice the multiplier $(1-j/(2M))_+$ minus $(1-j/M)_+$. Each of these last multipliers is averaging against a Fejér kernel on the common phase of the bottom orbitals. Gaussian invariance and Minkowski show $\|P_M f\|_4\le3\|f\|_4$, including vector amplitudes.

For $P_m f$, the squared discrepancy has expectation $O(1/C)$ by (48). Its fourth moment is $O(C)$ by (49), since $\mathbb E\|f\|^4=O(K)$. Interpolation bounds its $2r$th moment by $O(C^{2r-3})$. Under bias $2$ for the discarded part we have
$\mathbb E^{[2]}\|(f-P_m f)/\sqrt L\|^4=O(C)$. The first moment of this squared difference under bias $2$ is at most its original mass, by the second multiplier in the proof of (48). The mass is $O(1/C)$ by the mean hole bound.

For bias $r$, telescope the tail in pieces $g=(P_{2M}-P_M)f$ with $M=m,2m,4m,\ldots$ and $M<k$. Each piece has mass $O(\nu/M)$ and fourth moment $O(K)$. To estimate a piece use its own rectangle with parameter $M$ and volume $L_M$. Its hole count is bounded by $4M$. By (49) the second and fourth moments of $g/\sqrt{L_M}$ under its own bias $r$ are $O(\nu/M)$ and $O(M/\nu)$. Thus
\[
 \frac{\mathbb E\|g\|^{2r}}{K^{c_r}}
 =\frac{\mathbb E L_M^r}{K^{c_r}}\,
   \mathbb E_M^{[r]}\|g/\sqrt{L_M}\|^{2r}
 \le C_r(M/\nu)^{2r-3-c_r}.
\]
All constants are uniform in $M$ by the summable remainder in (14). Since
$2r-3-c_r=-(2-r)(3-r)/2<0$, the $2r$th roots sum geometrically. Returning to the original rectangle divides the unweighted $2r$th moment by $\mathbb E L^r$. This proves that on both sides of (50) the discarded amplitudes have $2r$th moments $o(C^{c_r})$. The same holds for the coupled difference of the truncated amplitudes. Thus the $L^{2r}$ norms agree up to $o(C^{c_r/(2r)})$. For $r\le1$ the same conclusion follows from (48), using subadditivity of the $2r$th power when $2r<1$.

For $Y_q$ the bias-$r$ moment equals $\mathbb E Y_q^r/\mathbb E L^r\sim C^{c_r}$ by (46). Hence its bias-$2$ moment is $(1+o(1))C^{c_r}$. At each fixed $C$, (47) and the bounded second moments after division by $L$ give the same result for $S/L$ under bias $2$. The last column is independent of this bias, so (44) contributes the factor $\Gamma(1+r)$ to the moment of $Y/L$. Applying the norm comparison in the reverse direction gives the same asymptotic under bias $r$, which proves (50) and
$\mathbb E Y^r\sim\Gamma(1+r)K^{c_r}$. Formula (14) proves (43). For the conclusion in total variation it suffices to use moments on an open interval inside $(0,2)$ and the decreasing density argument following Theorem B.

\subsection{Sharpness of the upper endpoint}
Fix $r>2$ and choose $1/2<b<(r-1)/2$. Put $n=4N$, take the maximally active product $\psi_0$ of \S1, and let $\phi$ occupy modes one and three in every block. With $t=n^{-b}$ use
\[
 \psi=\sqrt{1-t}\,\psi_0+\sqrt t\,\phi.
\]
These states are orthogonal, and the cross one-body entries vanish for $N\ge2$, since one transfer cannot change every block. Thus $\gamma=1-t^2$. The normalized Slater probability has $s$th moment of order $n^{c_s}$ at every fixed $s>0$, by the square Gaussian determinant and (14), summing the bounded remainders from $j=1$. The added normalized amplitude has $L^4$ norm $O(n^{1/4-b/2})=o(1)$, whereas its $L^{2r}$ norm grows as $n^{(r-1)/4-b/2}$. The normalized product amplitude stays bounded in both norms by Theorem B. The two triangle inequalities give the asserted second and higher moments. \hfill$\square$

\section*{Open question}\label{question}
For arbitrary pure inputs satisfying $\nu\to\infty$ and $\gamma\,\mathbb E X^2\to2$, does the empirical likelihood ratio $p_x/q_x$ under $q$ on one Haar circuit converge in probability to the mean-one exponential law?
\enlargethispage{1.9\baselineskip}
\section*{Acknowledgments}
The author used ChatGPT for mathematical exploration, proof development, literature searches and preparation of the manuscript.

\end{document}